\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Torsion approximation for groups of type F and closed nonaspherical manifolds},
 pdfauthor={Shiwei Chen},
 pdfsubject={Integral, cellular and analytic torsion along normal residual chains}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathcal D}
\newtheorem{maincor}[mainthm]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\PP}{\mathcal P}
\newcommand{\UU}{\mathcal U}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\an}{\mathrm{an}}
\DeclareMathOperator{\Clust}{Clust}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\GL}{GL}
\newcommand{\SLthree}{\mathrm{SL}_3}
\DeclareRobustCommand{\Lsq}{\ensuremath{L^2}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\fk}{\det\nolimits^{+}}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon~#1}}
\newcommand{\zenodo}[1]{\href{https://zenodo.org/records/#1}{Zenodo~#1}}
\begin{document}

\title[Torsion approximation for groups of type \(F\)]
 {Torsion approximation for groups of type \(F\)\\
  and closed nonaspherical manifolds}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 30, 2026}

\begin{abstract}
We construct a group with a finite classifying space on which every
normal residual chain misses the \Lsq{}-torsion by at least
\(3(\log 2)/4\) in normalized signed integral homology torsion.
On a second such group the joint cluster set of integral and cellular
torsion can be any nonempty closed subset of \([-\log 2,0]^2\), even
along chains cofinal among all finite quotients. Both groups have
vanishing \Lsq{}-Betti numbers and \Lsq{}-torsion \(-\log 2\).
A third example is linear over the integers and has two distinct
limits on the parity subchains of a pro-\(3\) cofinal chain, with
integral growth concentrated in degree three. The constructions use
finite classifying spaces built from tori. In a singular Heisenberg
calculation the least and greatest numbers of selected edges of one
type in maximum matchings determine the two finite invariants.
Smooth thickening gives the doubled joint prescription for integral
and analytic torsion on a closed nonaspherical manifold.
\end{abstract}

\maketitle

\section{Three kinds of approximation}

A finite classifying space \(Z=BG\) has a useful feature for the
study of approximation. Every connected cover \(Z_N=N\backslash
\widetilde Z\) is itself a classifying space. Its homology depends
only on the subgroup \(N\). We ask whether the torsion in this
homology recovers the \Lsq{}-torsion of \(G\), and how closely
the homological statistic tracks the cellular one on the same covers.

A group admitting such a \(Z\) has \emph{type \(F\)}. For a space or
group \(B\) with finitely generated integral homology write
\[
 \tau_j(B)=\log|\Tor H_j(B;\Z)|,\qquad
 \rho^\Z(B)=\sum_j(-1)^j\tau_j(B),
\]
using natural logarithms and taking the sum when it is finite.
In a finite based real chain complex \(V\) give the bases the
Euclidean metric and put
\[
 \rho(V)=-\sum_j(-1)^j\log\fk d_j .
\]
Here \(\fk\) is the product of the positive singular values, equal
to one in rank zero. For \(N\lhd G\) of index \(I_N<\infty\) put
\begin{equation}\label{eq:TS}
 T(N)=\frac{\rho^\Z(N)}{I_N},\qquad
 C_Z(N)=\frac{\rho(C_*(Z_N;\R))}{I_N}.
\end{equation}
The cells are lifted from a single CW structure on \(Z\). We use
the same sign for the group trace upstairs. We call a complex
det-\Lsq{}-acyclic if it is of determinant class and has zero
reduced \Lsq{}-homology. In particular all \(b_j^{(2)}\) vanish.

Our chains \(N_i\) consist of finite-index subgroups normal in the
whole group. They are descending and \emph{residual} if
\(\bigcap_i N_i=1\). We say \emph{profinitely cofinal} if every
finite quotient factors through \(G/N_i\) for all large \(i\),
and \emph{pro-\(p\) cofinal} for this condition restricted to finite
\(p\)-group quotients. Residually \(p\) means that those quotients
separate points. All chains we construct descend strictly. We may
adjoin \(N_0=G\). A constraint given by a finite quotient is imposed
starting at \(N_1\). We write \(\Clust\) for the set of subsequential
limits, using the same subsequence in both coordinates of a pair.
Throughout put \(a=\log 2\) and \(I_i=I_{N_i}\).

\begin{mainthm}[Concentration in degree three]\label{thm:main}
There exists a residually \(3\) group \(G_1\le\GL_n(\Z)\) with a
finite classifying space \(Z_1\) whose universal cover is
det-\Lsq{}-acyclic with \(\rho^{(2)}(G_1)=-a\). There is a pro-\(3\)
cofinal normal residual chain of \(3\)-power index such that, with
\(I_i=[G_1:N_i]\),
\begin{equation}\label{eq:main}
 \frac{\tau_j(N_i)}{I_i}=\mathbf 1_{\{j=3\}}c_i a+o(1),\qquad
 C_{Z_1}(N_i)=-c_i a+o(1),\qquad
 c_i=\begin{cases}1/4&i\text{ odd},\\3/4&i\text{ even}.\end{cases}
\end{equation}
In particular the two parity limits of \((T,C_{Z_1})\) are
\((-a/4,-a/4)\) and \((-3a/4,-3a/4)\).
\end{mainthm}

A pro-\(3\) cofinal chain can miss all quotients of order two.
We next impose every finite quotient. The first example gives an
inequality independent of the chain.

\begin{mainthm}[A uniform gap]\label{thm:uniform}
There exists a residually finite group \(G_U\) with a finite
classifying space \(Z_U\) whose universal cover is det-\Lsq{}-acyclic
with \(\rho^{(2)}(G_U)=-a\). Every descending normal residual chain
in \(G_U\) satisfies
\begin{equation}\label{eq:uniform}
 -a/4\ \le\ \liminf_i T(N_i)\ \le\ \limsup_i T(N_i)\ \le\ 0 .
\end{equation}
For \(j\ne3\), \(\tau_j(N_i)/I_i\to0\). There is a profinitely
cofinal normal residual chain along which
\((T,C_{Z_U})\to(-a/4,-a/4)\).
\end{mainthm}

Thus all integral accumulation values stay at least \(3a/4\) away
from the group invariant. The bound concerns integral homology on
every chain. The assertion for the cellular statistic specifies one
chain. On a different group even the two coordinates can be prescribed
independently.

\begin{mainthm}[Joint cluster sets]\label{thm:square}
There exists a residually finite group \(G_K\) with a finite
classifying space \(Z_K\) whose universal cover is det-\Lsq{}-acyclic
with \(\rho^{(2)}(G_K)=-a\). For every finite-index normal subgroup
\(M_0\lhd G_K\) and every nonempty closed \(E\subseteq[-a,0]^2\),
there is a profinitely cofinal normal residual chain with
\(N_1\le M_0\) and
\begin{equation}\label{eq:joint}
 \Clust\big(T(N_i),C_{Z_K}(N_i)\big)=E.
\end{equation}
\end{mainthm}

For instance \(\{(0,-a)\}\) gives the correct cellular limit and
zero signed integral limit. The singleton \(\{(-a,0)\}\) interchanges
the outcomes. The square is a range of realizable values. We make
no maximality assertion. (For prescribed joint cluster sets of
normalized log pseudodeterminants of a family of matrices in finitely
generated residually finite large groups, see
\cite[Theorem~1]{RequirebuzzJoint} and Section~\ref{sec:related}.)
The following result explains a difference
between the groups in these examples. Here \(H\) is the integral
Heisenberg group and \(A_X\) is the right-angled Artin group of the
graph of \(X\).

\begin{mainthm}[Integral representations]\label{thm:linear}
If \(X\) is the universal simplicial cover of a finite connected
flag complex with deck group \(H^k\), the action on generators gives
an embedding
\[
                 A_X\rtimes H^k\ \lhook\joinrel\longrightarrow\
                 \GL_n(\Z)
\]
for some finite \(n\). This includes \(G_1\). For \(k=6\) there
is a fixed such group of type \(F\), det-\Lsq{}-acyclic with
invariant \(-a\), realizing every \(E\) of Theorem~\ref{thm:square}
on normal residual chains without the cofinality or initial quotient
requirement. Both \(G_U\) and \(G_K\) contain \(\Gamma_3\) of
Proposition~\ref{prop:lock}. Each \(\Gamma_p\) is nonlinear over
every field. None of these examples
containing \(H\) embeds in a \(\mathrm{CAT}(0)\) group, a hyperbolic
group or a virtually compact special group.
\end{mainthm}

\newpage
\begin{maincor}[Closed manifolds]\label{cor:man}
There is a closed connected oriented smooth nonaspherical manifold
\(M\) with \(\pi_1 M=G_K\) and det-\Lsq{}-acyclic universal cover of
analytic \Lsq{}-torsion \(-2a\). For every \(M_0,E\) as in
Theorem~\ref{thm:square} its chains satisfy
\[
 \Clust\left(\frac{\rho^\Z(M_{N_i})}{I_i},
        \frac{\log T_{\an}(M_{N_i})}{I_i}\right)
    =2E=\{(2x,2y):(x,y)\in E\}
\]
for every fixed Riemannian metric on \(M\), lifted to the covers.
There is also such a manifold with group \(G_U\) and benchmark
\(-2a\) for which every normal residual chain has all normalized
signed integral accumulation values in \([-a/2,0]\).
\end{maincor}

\subsection{Which conjectures fail}
In L\"uck's formulation \cite[Setup~0.1, Definition~1.4 and
Conjecture~1.11]{LuckGrowth} one takes the limit of the normalized
finite invariant. Parts (1) and (3) ask for cellular torsion and,
under vanishing of the \Lsq{}-Betti numbers, signed integral torsion.
Part (2) concerns analytic torsion on closed Riemannian bases.
Theorem~\ref{thm:main} contradicts (1) and (3) on the whole chain
and separately on each parity subchain. Even on either subchain,
which is still normal, residual and pro-\(3\) cofinal, every limit
exists and the proposed equality fails. Theorems~\ref{thm:uniform}
and~\ref{thm:square} also give failures with full profinite
cofinality. Corollary~\ref{cor:man} refutes (2) and (3) together,
for example by taking \(E=\{(0,0)\}\).

For the integral assertion see also the published survey
\cite[Conjecture~8.9]{LuckSurvey} (Conjecture~7.11 in the preprint)
and Hughes--L\"uck \cite[Conjecture~1.2]{HL}. In the latter
the normalization is already included and the displayed endpoint
\(2m+1\) is unspecified for general finite complexes. We take the
finite sum over all degrees as in \cite{LuckGrowth}.

Okun--Schreve \cite[pp.~1--2]{OS} and Kevin Li, L\"oh,
Moraschini, Sauer and Uschold
\cite[Definition~1.2 and \S4.2.4]{KLi} discuss the group formulation
using the alternating sum of degreewise upper limits. Type \(F\)
implies type \(FL\) by the finite free cellular resolution. We check
the determinant condition in Section~\ref{sec:infinite}. Writing
\(a_{j,i}=\tau_j(N_i)/I_i\), Theorem~\ref{thm:main} gives
\[
 \sum_j(-1)^j\limsup_i a_{j,i}=-3a/4,\qquad
 \limsup_i\sum_j(-1)^j a_{j,i}=-a/4 .
\]
The exceptional degree is odd. Thus the degreewise formulation also
fails on the full chain and on each parity subchain.

The closed aspherical manifold questions of L\"uck
\cite[Conjecture~1.12]{LuckGrowth}, Kirstein--Kremer--L\"uck
\cite[Conjectures~6.8 and 6.11]{KKL} and Hughes--L\"uck
\cite[Conjecture~1.1]{HL} remain open here. In particular the
odd-dimensional assertion in Conjecture~6.11 requires residuality
in the full fundamental group of a closed aspherical manifold.
D'Ambrosio \cite[Theorem~1.2 and Lemma~3.1]{DAmbrosio} gives an
integral linear example with fully profinitely cofinal chains for
homological torsion. Our linear joint prescription in
Theorem~\ref{thm:linear} uses normal residual chains that miss a
quotient of order two.

\subsection{How the constructions fit together}
We start with a group ring element acting on the regular
representation of a group \(\Gamma\). Adding a sphere and a cell
realizes the element as a cellular differential, as in Kammeyer
\cite[\S5.2]{Kam}. This operation can destroy asphericity.
Section~\ref{sec:realization} instead uses the resulting complex
to index a diagram of tori and replaces the section by \(B\Gamma\).
Its relative chains retain the desired differential, shifted one
degree. This gives us actual subgroup homology.

There are two possible losses. A finite relative group can disappear
in an extension of free lattices. Even when the integral order is
known, the metric on free homology can affect the cellular answer.
Sections~\ref{sec:infinite} and~\ref{sec:finite} give a comparison
on free resolutions which accounts for both losses. For the
pro-\(3\) tower in Section~\ref{sec:chains} we work directly with the pair of covered
spaces, using a cyclic cover of \(3\)-power degree.

The Heisenberg determinants of Section~\ref{sec:input} give the
two constants of Theorem~\ref{thm:main}. On cofinal chains in
\(H\) this determinant converges to the infinite one. The graph
of groups in Section~\ref{sec:prime} changes which finite quotients
of \(H\) are visible. Section~\ref{sec:all} then proves
Theorem~\ref{thm:uniform}.
To obtain \eqref{eq:joint} we need an additional effect. Two
independent Heisenberg factors give a singular finite matrix. Its
maximal minors enter the integral order through their greatest
common divisor and the cellular determinant through their Euclidean
norm. Sections~\ref{sec:mixed}--\ref{sec:prescribe} compute both
and vary the two periods. Sections~\ref{sec:reflection}
and~\ref{sec:smooth} develop the linear and manifold consequences.
Section~\ref{sec:related} compares the constructions with earlier work.

\section{A finite aspherical realization}\label{sec:realization}

Let \(\Gamma\) be a residually finite group with finite connected
classifying space \(B\), with a chosen vertex. Use a finite list
of pairs \((D_\nu,d_\nu)\) with \(D_\nu\in\Z\Gamma\) and
\(d_\nu\ge3\). Repetitions are allowed. The space built in this
section depends on this list. We will keep it fixed as the finite
quotients vary.

\subsection{A marked pair}
Use free left modules for cellular chains on universal covers.
For a group ring element \(b\), write \(R_b\) for right multiplication
on coefficients, so that \(R_b(g)=gb\). For real coefficients
inversion of the group basis is a linear unitary carrying \(R_b\)
to left multiplication by \(b^*\). The singular laws of a square operator and its adjoint
agree, since the traces of all positive powers of their Gram
operators agree by cyclicity, and the total masses agree. Polynomial
approximation on a common compact spectral interval suffices.
Thus left convolution and right multiplication give the same log
determinants in the applications below. Right multiplication by a
multiplier supported in a subgroup preserves its left cosets,
whereas left multiplication preserves its right cosets. Thus the
group trace of its singular law is unchanged by enlarging the group.
In finite groups the same holds with traces divided by group order.

Following Kammeyer \cite[Theorem~8 and \S5.2, (21)--(22)]{Kam},
wedge \(B\) with a sphere \(S^{d_\nu-1}\) for each entry and attach
one \(d_\nu\)-cell for that entry. If \(D_\nu=\sum n_g g\), pinch
the attaching sphere into spheres indexed by the support. On the
\(g\)-summand use a whisker in \(B^{(1)}\) representing \(g\) and
a map of degree \(n_g\) to the corresponding sphere. Use a constant
map for empty support. Let \(Y\) be the resulting complex. Each
lift starts the whisker at a chosen vertex and ends it at the
specified translate. Thus the new boundary on the translate at
\(h\) is \(hD_\nu\). The map misses the open cells of \(B\) of
dimension at least two and all other new spheres and balls. This
also excludes cross terms between entries in adjacent degrees.

After the new spheres are collapsed the attaching maps have values
in a graph. Since \(d_\nu-1\ge2\), they extend over their balls
in that graph. This gives a cellular retraction \(f_0:Y\to B\)
inducing an isomorphism on fundamental groups and the projection
onto the first summand in
\[
 C_*(\widetilde Y)=C_*(\widetilde B)\oplus
 \bigoplus_\nu[\,\Z\Gamma\xrightarrow{R_{D_\nu}}\Z\Gamma\,]_{d_\nu,d_\nu-1}.
\]
The subscripts give the source and target degrees.

Replace \(Y\) by a finite connected simplicial complex up to based
homotopy equivalence, using simplicial approximation and mapping
cylinders for the attachments. Subdivide it once to obtain a flag
complex \(L\). This means every clique spans a simplex, since
pairwise comparable faces form a chain. Mark \(\pi_1 L=\Gamma\)
by the equivalence and \(f_0\). Let \(F=|\sd L|\), where \(\sd\)
is barycentric subdivision, and take a based cellular representative
\(f:F\to B\) of this composite. It is also cellular on \(L\),
since each old skeleton is contained in the new one. Write
\[
 M_f=(F\times[0,1])\cup_{(x,1)\sim f(x)} B ,
\]
with \(F\) identified with the free end at zero. We use the cone
convention \(\partial(e,l)=(\partial e+fl,-\partial l)\) on chains.

\begin{lemma}\label{lem:pair}
Over \(\Z\Gamma\) there is an integral chain homotopy equivalence
\begin{equation}\label{eq:split}
 C_*(\widetilde M_f,\widetilde F)\ \simeq\
 \Cone(\widetilde f_*)\ \simeq\
 \bigoplus_\nu
 [\,\Z\Gamma\xrightarrow{-R_{D_\nu}}\Z\Gamma\,]_{d_\nu+1,d_\nu}.
\end{equation}
It descends to every finite cover associated with \(U\lhd\Gamma\).
\end{lemma}

\begin{proof}
Orient the cylinder cells to obtain the displayed cone. The marked
equivalence and the based homotopy lift, giving an integral chain
homotopy equivalence on the source and a homotopy of maps to the
target. Chain-homotopic maps have isomorphic algebraic cones by the
triangular change using the homotopy. A chain equivalence of sources
induces a chain equivalence of cones, for example by the split
filtration by target and suspended source. This also justifies using
the simplicial chains on \(L\) in place of those on \(\sd L\).
The identity cone on the entire core contracts, leaving the
suspended summands. All homotopies descend under coinvariants.
\end{proof}

\subsection{The torus diagram}
For a simplicial complex \(P\), let \(T_\sigma=(S^1)^\sigma\)
for each nonempty face \(\sigma\). Use the one-vertex cell structure
on each circle, based at \(1\). Inclusions of faces give coordinate
inclusions of tori by inserting \(1\)'s. Define \(\D(P)\) by taking
one block
\begin{equation}\label{eq:flag}
        T_{\sigma_0}\times\Delta^p
     \qquad(\varnothing\ne\sigma_0<\cdots<\sigma_p)
\end{equation}
for each strict flag. On the face of the simplex obtained by
deleting \(\sigma_j\), glue to the shortened flag by the identity
on torus coordinates for \(j>0\), and by \(T_{\sigma_0}\to
T_{\sigma_1}\) for \(j=0\). Thus \(\D(P)\) is the homotopy colimit
over the nonempty faces. It projects to \(|\sd P|\) and has the
section given by the identity points. The section is a subcomplex.

Write \(\D=\D(L)\) and let \(s:F\to\D\) be the section. Form
\begin{equation}\label{eq:pushout}
        Z=\D\cup_{s(F)=F}M_f,\qquad G=\pi_1 Z .
\end{equation}
Attaching \eqref{eq:flag} in increasing order of \(p\) by cellular
maps, and using the cellular cylinder, gives a finite CW structure.
The inclusion \(F\to M_f\) induces an isomorphism of fundamental
groups, so van Kampen gives \(\pi_1\D\cong G\).
The map \(\D\to F\xrightarrow{f}B\) agrees on the section with
the retraction \(M_f\to B\). We obtain a retraction \(Z\to B\)
and a split epimorphism
\[
                    \pi:G\longrightarrow \Gamma .
\]
Using the basepoint path in the cylinder, the two inclusions of
\(B\) and \(F\) give the same subgroup \(\Gamma\) of \(G\).

The coordinate maps to \((S^1)^{V(L)}\) on all blocks agree
under the identifications and extend constantly over \(M_f\).
On each \(T_\sigma\) this map detects its entire fundamental group,
so these subgroups inject in \(G\). Multiplying the coordinates
gives an epimorphism
\begin{equation}\label{eq:height}
 \ell:G\longrightarrow\Z,\qquad
 \ell|_{\Gamma}=0,\qquad \ell(\text{each positive coordinate loop})=1 .
\end{equation}

\subsection{Including the empty face}
Write \(\D^+(P)\) for the same diagram with the empty face allowed,
with \(T_\varnothing\) a point. The extra flags form the cone on
the section. Write \(S_P\) for the ordinary union of the tori
including their common origin. We give all unions the weak CW
topology, also for infinitely many tori.

\begin{lemma}\label{lem:gluing}
If \(P\) is finite dimensional, the projection
\(\D^+(P)\to S_P\) forgetting the flag is a homotopy equivalence.
\end{lemma}

\begin{proof}
Filter both spaces by the maximum cardinality of the faces used.
Stage zero consists of a point. For a face \(\sigma\) of size \(b>0\)
let \(B_\sigma\) be the diagram space on all its proper faces,
including the empty one, and let \(C_\sigma\) be the union of the
corresponding coordinate subtori in \(T_\sigma\). The diagram on
all faces of \(\sigma\) is the mapping cylinder \(P_\sigma\) of
\(B_\sigma\to T_\sigma\). The last barycentric coordinate of the
terminal face \(\sigma\) is the cylinder parameter. In particular
\(P_\sigma\to T_\sigma\) is a homotopy equivalence, and
\(B_\sigma\to C_\sigma\) is one by induction applied to the
boundary of \(\sigma\).

The passage from stage \(b-1\) to stage \(b\) is the pushout
attaching \(\coprod_{|\sigma|=b}P_\sigma\) along
\(\coprod_{|\sigma|=b}B_\sigma\). For the ordinary union it attaches
\(\coprod_{|\sigma|=b}T_\sigma\) along
\(\coprod_{|\sigma|=b}C_\sigma\). Indeed coordinate intersections
satisfy \(T_\sigma\cap T_\tau=T_{\sigma\cap\tau}\), and distinct
faces of size \(b\) meet only over earlier stages. These are
topological pushouts by the weak CW topology. In both diagrams
the inclusions of the attaching ends into the \emph{new} pieces
are CW cofibrations. Thus both pushouts compute homotopy pushouts,
as one also sees by inserting mapping cylinders on the attaching
ends. The gluing lemma applies to the three objectwise equivalences.
The maps from the coproducts to the old stages need not be injective.
There are only finitely many sizes, proving the result.
\end{proof}

\subsection{The cover marked by the retraction}
Let \(X\) be the lifted simplicial complex on the universal cover
of \(L\). It is locally finite and flag. Indeed the vertices of a
clique project to distinct vertices since every edge projects to
an edge. Their images span a simplex. Lifting this simplex at one
vertex recovers all the other vertices by uniqueness of edge lifts.
The same argument applies to the intermediate covers.

For a flag complex \(P\) denote by \(A_P\) the right-angled Artin
group on its graph, with one generator per vertex and one commutator
relation per edge.

\begin{proposition}\label{prop:aspherical}
The space \(Z\) is a finite \(K(G,1)\), and
\[
                    G\cong A_X\rtimes \Gamma
\]
with \(\Gamma\) acting on generators by deck transformations of \(X\).
\end{proposition}

\begin{proof}
Pull back \(\widetilde B\to B\) by the retraction \(Z\to B\).
The result is the connected cover for \(\ker\pi\). On \(\D\) the
cover is pulled back from \(F\), and a lift of a flag carries the
same torus. The cylinder pulls back to the cylinder of the lift
\(\widetilde f:|\sd X|\to\widetilde B\). The restrictions to the
two pieces and their intersection are connected because their
fundamental groups map onto \(\Gamma\). Thus the cover is
\[
       \widehat Z=\D(X)\cup_{|\sd X|}M_{\widetilde f}.
\]
Collapsing the contractible CW subcomplex \(\widetilde B\) is a
homotopy equivalence by the cofibration property. The quotient is
\(\D(X)\) with the cone on its section attached, exactly
\(\D^+(X)\). Lemma~\ref{lem:gluing} gives a homotopy equivalence
\(\widehat Z\to S_X\).

The one- and two-cells of \(S_X\) give the indicated presentation
of \(A_X\). Every sphere in \(S_X\) has compact image and so lies
in a finite CW subcomplex, hence in the Salvetti complex of a
finite full subgraph. The latter is aspherical by the Salvetti
theorem \cite[Theorem~2.6]{Charney}, since \(X\) contains all
cliques as faces. It follows that all higher homotopy groups of
\(S_X\), hence of \(Z\), vanish.

The collapse and projection are \(\Gamma\)-equivariant maps and ordinary
homotopy equivalences. A path in \(\widetilde B\) from the chosen
basepoint to its \(h\)-translate maps to the constant path at the
vertex of \(S_X\). Thus basepoint transport for the splitting by
\(B\) identifies conjugation by \(h\) on the kernel with the
permutation of coordinate loops induced by \(h\). This gives the
stated action without requiring an equivariant contraction of
\(\widetilde B\).
\end{proof}

This semidirect product is a graph-wreath product
\cite[Theorem~A and \S3.1]{KM}. The lifted Artin action occurs in
Leary \cite[proof of Corollary~10.5]{Leary} and Leary--Vankov
\cite[\S2]{LV}. Requirebuzz
\cite[Theorem~3, Lemmas~5--6, \S4.3, Proposition~9 and \S7, p.~11]{RequirebuzzNS}
uses graph-wreath products and a cone resolution, including a cyclic
diagonal cone comparison, to realize small
singular spectra in finite classifying spaces. The construction
there allows cyclic vertex groups. D'Ambrosio
\cite[Proposition~4.1]{DAmbrosio} also uses a cyclic product
and clique comparison for finite-cover integral torsion (see
Section~\ref{sec:related}). Here we will use both the
actual pair \((Z,\D)\) and a resolution comparing integral lattices
and homology metrics on its covers.

\begin{lemma}\label{lem:resid}
The group \(G\) is residually finite. If \(\Gamma\) is residually
\(p\), then \(G\) is residually \(p\).
\end{lemma}

\begin{proof}
The projection detects any nontrivial deck coordinate. For a
nonidentity word in \(A_X\) let \(W\) be its finite vertex support.
Only finitely many nonidentity deck transformations send a vertex
of \(W\) into \(W\) or into the neighbors of another vertex of \(W\),
by local finiteness and freeness on vertices. Choose a finite-index
normal \(U\lhd\Gamma\) avoiding them, of \(p\)-power index in the
second case. Then \(W\) projects to an induced subgraph of
\(U\backslash X\). In fact an edge downstairs lifts at any prescribed
initial lift, so no new adjacency can occur.

Killing generators outside an induced subgraph is a retraction
onto its Artin group. Thus the word survives in the Artin group
of the finite quotient graph. This group is residually \(p\)
for every prime by Berlai--Ferov \cite[Corollary~4.5]{BF}, also
by Toinet \cite[Theorem~6.15]{Toinet} applied to the identity
conjugacy class. Intersect the kernel of a separating finite
\(p\)-quotient with all its \(\Gamma/U\)-translates. The resulting
quotient embeds in a finite product of \(p\)-groups and carries the
action. Its semidirect product with \(\Gamma/U\) separates the
word and is a \(p\)-group when \(\Gamma/U\) is one.
\end{proof}

\section{The infinite torsion and its sign}\label{sec:infinite}

\subsection{Conventions and determinant class}
For a finite free \(\Gamma\)-CW complex, complete its based cellular
complex using \(\ell^2(\Gamma)\). Use the group trace at the identity
and the ordinary matrix trace. For a differential \(B\) let
\(\mu_B\) be the trace distribution of \(|B|=(B^*B)^{1/2}\). Write
\[
 \log\fk B=\int_{(0,\infty)}\log s\dd\mu_B(s),\qquad
 \rho^{(2)}=-\sum_j(-1)^j\log\fk\partial_j .
\]
Thus the kernel is omitted in this convention
\cite[Definitions~3.11 and 3.29]{LuckBook}. Determinant class means
that each integral is finite. We call the complex
\emph{det-\Lsq{}-acyclic} if it is of determinant class and all
its reduced \Lsq{}-homology groups vanish.

Residual finiteness gives soficity and hence the Determinant
Conjecture by Elek--Szab\'o \cite[Theorem~5]{ES}. We recall the
direct argument in our setting. For any integral group ring matrix
\(B\) over a countable residually finite group, use a normal residual chain and normalize
the finite regular traces by the quotient order. The spectra of the
Gram matrices lie in a common bounded interval by finite support.
Traces of fixed polynomials in them eventually agree with the
infinite traces, since only finitely many group elements occur and
only the identity contributes eventually. This gives weak convergence
of the singular laws. The product of the nonzero eigenvalues of
each finite Gram matrix is a positive integer by its characteristic
polynomial. Thus the finite log integrals omitting zero are nonnegative.

For \(M>0\), the function taking value zero at zero and value
\(\max\{\log s,-M\}\) at \(s>0\) is bounded and upper semicontinuous
on the common interval. Its infinite integral is at least the upper
limit of the finite integrals of this function, hence nonnegative.
Letting \(M\to\infty\) by monotone convergence after subtraction
from a common upper bound gives \(\log\fk B\ge0\). This is a
one-sided estimate. It does not identify the limiting logarithms.

\subsection{Changing resolutions}
We recall the additivity we need from L\"uck
\cite[Theorem~3.35(1), Lemmas~3.39 and~3.41]{LuckBook}, see also
Hughes--L\"uck \cite[Definition~2.6 and Theorem~2.7]{HL}.
For a degreewise isometrically split short exact sequence of finite
Hilbert chain complexes, det-\Lsq{}-acyclicity of two terms implies
that of the third, and torsions add. Indeed weak exactness gives
vanishing of the third reduced homology. The long homology complex
is then zero, and the metric terms of the splittings vanish.

We can also change between finite based free complexes by integral
chain homotopy equivalences over our group rings. To see the torsion
assertion, the comparison cone has an integral contraction \(s\).
The odd-to-even block of \(d+s\) is invertible over the group ring,
since \((d+s)^2=1+s^2\) and \(s^2\) is nilpotent. Its log determinant
computes the torsion of the contraction by the cited lemmas.
The matrix and its inverse have uniformly bounded norms upstairs
and on all finite quotients. In the latter the absolute determinants
are one. The Gram spectra belong to a common compact subinterval
of \((0,\infty)\), so polynomial approximation of \(\log\) there
and convergence of traces give log determinant zero upstairs.
Now apply additivity to the cone. In particular free resolutions
can be compared by the integral comparison theorem. A finite
classifying space also implies torsion-freeness, since a subgroup
of prime order would have finite integral cohomological dimension.
Thus the group invariant is computed on \(\widetilde Z\)
\cite[Definition~2.11]{HL}.

\subsection{The clique comparison}
Set \(\A=A_X\), with generator \(g_v\) for a vertex \(v\) of \(X\).
For \(P=X,\widetilde B\) set
\[
 M(P)=\Z\A\otimes_\Z C_*(P),\qquad
 (b,\gamma)(c\otimes\sigma)=b\,\gamma(c)\otimes\gamma\sigma .
\]
Use unaugmented chains, with simplices of \(X\) ordered by a vertex
order on \(L\). Every simplex has trivial deck stabilizer, since
a stabilizer fixes the barycenter. The resulting complexes are finite and based free over
\(\Z G\). In fact induction from \(\Gamma\) identifies
\((c,\gamma)\otimes\sigma\) with \(c\otimes\gamma\sigma\).
Let \(F_*=1\otimes\widetilde f_*:M(X)\to M(\widetilde B)\).

On the modules of \(M(X)\) replace the simplicial differential by
the weighted deletion
\[
 d_W(c\otimes\sigma)=
 \sum_{i=0}^q(-1)^i c(g_{v_i}-1)\otimes
     [v_0,\ldots,\widehat v_i,\ldots,v_q],
 \quad \sigma=[v_0,\ldots,v_q],\quad q>0.
\]
Call this complex \(W\), with zero differential out of degree zero.
The factors within a simplex commute. Thus opposite deletion orders
cancel, and
\[
 \Theta(c\otimes\sigma)=c\prod_{v\in\sigma}(g_v-1)\otimes\sigma
\]
defines a chain map \(W\to M(X)\). The cubical formula occurs in
Papadima--Suciu \cite[(14)]{PS}. For the product of differences,
including the identity on the empty clique, see Yifeng Li
\cite[Proposition~11.3(ii)]{YLi}. Form
\begin{equation}\label{eq:cones}
 \PP=\Cone(F_*\Theta),\qquad \UU=\Cone(F_*),\qquad
 \Phi=(1,\Theta):\PP\longrightarrow\UU .
\end{equation}

\begin{lemma}\label{lem:resolution}
With the natural augmentation \(\PP\) is a finite free resolution
of \(\Z\) over \(\Z G\).
\end{lemma}

\begin{proof}
The universal cover of \(S_X\) has vertices \(\A\) and a cube
based at \(c\in\A\) for each nonempty clique, with upper \(v\)-face
based at \(cg_v\) and lower face based at \(c\). The lift fixing
the identity vertex gives the deck action of \(\Gamma\) on these
labels, and \(\A\) acts by left translation. Map \(\PP\) onto its
cubical chains by \(1\otimes\epsilon_{\widetilde B}\) in degree zero
and by \((e,l)\mapsto(-1)^{j-1}l\) for \(j>0\), identifying a
simplex of size \(j\) with the corresponding cube. For \(j\ge2\)
the two signs agree since
\((-1)^{j-2}(-d_W l)=(-1)^{j-1}d_W l\). In degree one the core
boundary augments to zero and
\(\epsilon_{\widetilde B}\widetilde f_*[v]=1\), giving
\(c(g_v-1)\). Thus this is an augmented chain map.

The kernel is \(\Z\A\) tensored with the chains of the contractible
\(\widetilde B\), with degree zero replaced by the augmentation
kernel. It is acyclic. The cubical space is contractible by
Proposition~\ref{prop:aspherical} and its proof. This proves exactness.
In passing to subgroups we take coinvariants of \(\PP\). The cubical
vertex module has stabilizer \(\Gamma\) and would in general lose
homology under ordinary coinvariants.
\end{proof}

\begin{proposition}\label{prop:up}
Suppose each \(R_{D_\nu}\) on \(\ell^2(\Gamma)\) is injective and
has finite log determinant \(m_\nu\). Then \(\widetilde Z\) is
det-\Lsq{}-acyclic and
\begin{equation}\label{eq:infty}
             \rho^{(2)}(G)=\sum_\nu(-1)^{d_\nu}m_\nu .
\end{equation}
\end{proposition}

\begin{proof}
An injective square multiplier has dense image by equality of the
kernel dimensions for it and its adjoint. By induction and
\eqref{eq:split}, \(\UU\) is det-\Lsq{}-acyclic. Its torsion is
the right side of \eqref{eq:infty}, since each source degree is
\(d_\nu+1\). This cancels the entire complex of the core before
taking any numerical torsion. No acyclicity assumption on
\(\widetilde B\) as an \Lsq{}-complex is necessary.

In orbit bases \(\Phi_j\) has identity blocks and right multipliers
by clique products. A clique subgroup is free abelian on its
vertices by retraction. Its multiplier has symbol
\(\prod_{v\in\sigma}(u_v-1)\) on the corresponding torus. It is
nonzero almost everywhere and its log modulus is integrable of
mean zero, since for Haar probability on \(\T\)
\[
                 \int_\T\log|1-u|\dd u=0 .
\]
This follows by Jensen's formula and the integrable logarithmic
singularity at one. Induction preserves the singular law. Filter
\(\Cone(\Phi)\) by original chain degree on both copies. The
subquotients are the two-term maps \(\Phi_j\) in degrees \(j+1,j\),
so by the orthogonal splittings the cone is det-\Lsq{}-acyclic of
torsion zero. Apply additivity again to
\(\UU\hookrightarrow\Cone(\Phi)\twoheadrightarrow\Sigma\PP\),
where suspension reverses the sign. This gives the same vanishing
and torsion for \(\PP\) as for \(\UU\). Lemma~\ref{lem:resolution}
and the comparison of resolutions finish the proof.
\end{proof}

\section{Integral and metric comparison in finite covers}\label{sec:finite}

The comparison in \eqref{eq:cones} has a finite version with
different errors for the two statistics. We allow singular
reductions throughout. Write \(b_j\) for a rational Betti number.

\subsection{Two facts about based complexes}
Suppose \(V\) is a finite free integral chain complex with its
chosen bases orthonormal. Write \(Z_j^\circ=\ker d_j\) and
\(B_j^\circ=\im d_{j+1}\) for the integral cycles and boundaries.
Use \(\vol\) for the covolume in the real span, taking value one
for the zero lattice. Denote by \(\Reg_j\) the covolume of free
homology in the real homology with quotient metric, equivalently
in the harmonic space. Then
\begin{equation}\label{eq:reg}
 \rho(V_\R)=\sum_j(-1)^j\big(\log|\Tor H_j(V)|-\log\Reg_j\big).
\end{equation}
Indeed the cycle lattice is primitive. Extending its basis in the
chain lattice, then projecting the extra vectors orthogonally to
the complement of the cycles, gives a lattice of covolume
\(1/\vol Z_j^\circ\). The differential carries this lattice
bijectively onto \(B_{j-1}^\circ\). Saturating \(B_j^\circ\) inside
\(Z_j^\circ\) divides its volume by the torsion order. Projection
of the remaining lattice to homology therefore gives
\[
 \fk d_j=\vol Z_j^\circ\,\vol B_{j-1}^\circ,\qquad
 \vol Z_j^\circ=\frac{\vol B_j^\circ\,\Reg_j}{|\Tor H_j(V)|}.
\]
Taking the signed sum proves \eqref{eq:reg}.

In particular a fixed integral chain homotopy equivalence over a
group ring changes the finite cellular log torsion by at most
\(O(\sum_j b_j)\) in all finite covers. The equivalence and a fixed
homotopy inverse have uniformly bounded operator norms by their
finite coefficient sums. On real homology the induced inverse maps
have the same bounds by minimizing over representatives. They
identify the free lattices and so change the log covolumes by
\(O(b_j)\) in degree \(j\).

For a real chain isomorphism \(P:V\to V'\) we will also use
\begin{equation}\label{eq:isometry}
 |\rho(V')-\rho(V)|\le
 \sum_j\big|\log|\det P_j|\big|
 +\sum_j\big|\log|\det H_j(P)|\big|.
\end{equation}
Determinants between metric spaces are in orthonormal bases.
Use the filtration by boundaries, cycles and chains, with quotient
metrics. The determinant on chains is the product on the three
successive quotients. The differential identifies chains modulo
cycles in degree \(j\) with boundaries in degree \(j-1\), with
absolute determinant \(\fk d_j\). Taking determinants in this
commuting square and alternating cancels the two occurrences of
each boundary determinant, proving \eqref{eq:isometry}.

\subsection{A uniform comparison}
Fix \(U\lhd\Gamma\) of index \(h\), put \(Q_U=\Gamma/U\), and let \(D_{\nu,U}\) denote the integral right multiplier
on \(\Z Q_U\). Write
\begin{equation}\label{eq:coeff}
 \alpha_\nu=\frac{\log|\Tor\coker D_{\nu,U}|}{h},\quad
 \beta_\nu=\frac{\log\fk D_{\nu,U}}h,\quad
 \epsilon=\sum_\nu\frac{\dim_\Q\ker(D_{\nu,U}\otimes\Q)}h .
\end{equation}
All these numbers can be computed on the image of each supporting
subgroup by coset repetition. They are uniformly bounded. For an
integer matrix the product of its positive singular values is at
least one by the Gram characteristic polynomial. The torsion order
of its cokernel is the gcd of the rank-size minors by Smith form
and is at most that product by exterior powers. Uniform bounds on
the operator norms give the assertion after division of the logs by
\(h\).

Let \(\A\twoheadrightarrow B_0\) be a finite equivariant quotient
of order \(b\) on which \(U\) acts trivially. Write \(b_v\) for the
label of \(g_v\) in \(B_0\). Choose a prime \(m\nmid b\), and
adjoin a cyclic factor \(C_m=\langle w\rangle\) with trivial deck
action. Use the homomorphism
\begin{equation}\label{eq:product}
 G\longrightarrow (B_0\times C_m)\rtimes Q_U,\qquad
 g_v\longmapsto (b_v,w),\qquad
 \gamma\longmapsto\gamma U\quad(\gamma\in\Gamma).
\end{equation}
It is onto. Raising any Artin generator to the order of its first
label gives a generator of the pure cyclic factor. For the kernel
\(N\) we have
\[
 N=\ker(\A\to B_0\times C_m)\rtimes U,\qquad
 N\cap\Gamma=U,\qquad I_N=hbm .
\]
For a closely related cyclic-product comparison for homological
torsion preserving a prescribed finite quotient, see D'Ambrosio
\cite[Proposition~4.1]{DAmbrosio} and Section~\ref{sec:related}.

\begin{proposition}\label{prop:transfer}
For the kernels in \eqref{eq:product}, with constants depending
only on the fixed complexes and maps,
\begin{equation}\label{eq:transfer}
\begin{aligned}
 \frac{\tau_j(N)}{I_N}
   &=\sum_{d_\nu=j}\alpha_\nu+O\left(\frac{\log(2m)}m\right),\\
 \frac{b_j(N)}{I_N}&=O(1/m+\epsilon),\\
 C_Z(N)&=\sum_\nu(-1)^{d_\nu}\beta_\nu+
   O\left(\frac{\log(2m)}m+\epsilon\log(2bm)\right).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Take coinvariants in \eqref{eq:cones} first by the fibre kernel
and then by \(U\). The second operation changes only the cell
labels since \(U\) acts trivially on \(Q=B_0\times C_m\). This
gives the orbit bases of the coinvariants. In particular
\[
 \UU_N=\Z[Q]\otimes\Cone((f_U)_*),
\]
where \(f_U\) acts on the covers of \(L,B\) associated to \(U\).
The weights in \(\PP_N\) are the right multipliers \(b_v w-1\).
They are well defined on the lifted vertex orbits. This is an
identification by permutations of bases.

\smallskip
\noindent\emph{The integral splittings.}
In \(\Z[C_m]\) the norm vector \(\xi=\sum_{j=0}^{m-1}w^j\)
has augmentation \(m\). If \(J_m\) is the kernel of augmentation,
\(\Z\xi\oplus J_m\) has index \(m\). Both summands are preserved by
the cyclic action and are orthogonal over \(\R\). Tensor with
\(\Z[B_0]\). The sum of the two resulting subcomplexes in
\(\PP_N\) has index \(m^b\) per lifted core cell or simplex of
the \(U\)-cover. The sum of log indices is \(O(hb\log m)\).
The norm part is integrally the old complex without the cyclic
factor, and isometric to it over \(\R\) upon using
\(\xi/\sqrt m\). Its total rank, Betti sum, log torsion orders
and absolute cellular log torsion are \(O(hb)\). Indeed it has
\(O(hb)\) cells with uniformly bounded boundary norms. Apply the
integer matrix bounds above to incoming boundaries, whose
cokernels differ from homology by a free quotient.

On \(\Z[B_0]\otimes J_m\), a label \(b_v\) of order \(s\) has
\[
                  |\det(b_v w-1)|=m^{b/s}.
\]
Each \(s\)-cycle on \(B_0\) combines with \(C_m\) into one
\(sm\)-cycle because \((s,m)=1\). On the augmentation quotient
one sees the original \(s\)-cycle. The factor
\((1-X^{sm})/(1-X^s)\) on the kernel evaluates to \(m\) at
\(X=1\). Taking the product over cliques, \(\Phi\) on the
augmentation part is an integral injection and a real chain
isomorphism, with total log index \(O(hb\log m)\).

For either inclusion, if the quotient complex is finite \(V\),
the induced homology kernel and cokernel have orders at most
\(|V_{j+1}|\) and \(|V_j|\) by exactness. A lift of a torsion
element of the image is torsion, since some multiple is in the
finite kernel. The remaining target torsion modulo image torsion
injects in the cokernel. Thus both inclusions together change the
log torsion in each degree by \(O(hb\log m)\), even when there
is free homology.

On the target augmentation part, \eqref{eq:split} gives
\(b(m-1)\) copies of the reduced list of two-term complexes.
Each block contributes a free kernel in degree \(d_\nu+1\)
and the cokernel in degree \(d_\nu\), of equal free ranks.
The total real homology dimension of this part is
\(2hb(m-1)\epsilon\). Dividing by \(hbm\) and restoring the
factor \(1-1/m\) at cost \(O(1/m)\) gives the first two estimates.

\smallskip
\noindent\emph{The metric on homology.}
On the augmentation part the chain term of \eqref{eq:isometry}
is bounded by the log indices already computed, since the
coefficient lattices have identical metrics on both sides. Each
difference operator is normal and its eigenvalue moduli are at
least \(2\sin(\pi/(sm))\ge4/(sm)\) there. Hence \(\Phi\) and its
inverse have norms at most \((2bm)^{O(1)}\), as clique size is
bounded. The same applies to their maps on quotient homology.
Its dimension just computed gives the error
\(O(\epsilon\log(2bm))\) after normalization. In particular this
logarithm has no dependence on \(h\).

The target differential is identity on the coefficient factor
tensored with the ordinary cone differential. Choose an orthonormal
real basis on that factor and apply the fixed integral comparison
\eqref{eq:split} separately to each ordinary cone. Formula
\eqref{eq:reg} bounds the metric cost by a constant times total
Betti number. This step does not require that orthonormal basis
to be integral. Each differential from degree \(d_\nu+1\)
contributes \((-1)^{d_\nu}h\beta_\nu\) per copy. Add the norm
part by orthogonality, and apply the same fixed-equivalence bound
to the comparison of \(\PP\) with cellular chains, using
Lemma~\ref{lem:resolution}. The second estimate absorbs this last
cost, proving the third.
\end{proof}

\subsection{Preserving a finite quotient}\label{sec:constraint}
Suppose a kernel \(M\lhd G\) of finite index is prescribed. Take
for \(B_0\) the actual image of \(\A\) in \(G/M\), with the
action by conjugation. Choose \(m\) next, arbitrarily large and
prime to \(b\). For every finite-index normal
\(U\lhd\Gamma\) with \(U\le M\cap\Gamma\), the kernel
in \eqref{eq:product} lies in \(M\). Its two components separately
die in \(G/M\), whether or not the fibre and deck images there
intersect. Thus \(b,m\) can be fixed before taking \(U\) small
enough to control \(\epsilon\log(2bm)\).

The group \(G\) is finitely generated, so its finite-index normal
subgroups can be enumerated, by counting homomorphisms to finite
permutation groups. Taking \(M\) at step \(i\) to be the intersection
of a prescribed initial kernel, the preceding kernel and the next
enumerated subgroup gives a profinitely cofinal chain whenever we
can make the required choices of \(U\). Residual finiteness then
gives trivial intersection. Strictness will follow by restriction
to the particular subgroups on which the multipliers are supported.

\section{The Heisenberg input}\label{sec:input}

With commutator \([x,y]=xyx^{-1}y^{-1}\) write
\[
 H=\langle x,y,z\mid xyx^{-1}=yz,\ [x,z]=[y,z]=1\rangle
   =\langle y,z\rangle\rtimes\langle x\rangle .
\]
This is the upper unitriangular integral group of size three,
using the elementary generators in positions \(12,23,13\).
We use either \(y^u z^v x^w\) or \(x^u y^v z^w\) as normal form.
In the latter coordinates the product adds the central correction
\(-vu'\) for the second triple \((u',v',w')\).
Let \(K\) be the compact Heisenberg nilmanifold
\(H\backslash H_3(\R)\), where \(H_3\) denotes the upper
unitriangular group of size three. The real group is contractible
in its three matrix coordinates. Left translation by the integral
group is free and properly discontinuous, and reduction of the two
horizontal coordinates followed by the central coordinate gives
a compact fundamental region. Thus \(K\) is a finite \(K(H,1)\).

For Kammeyer's standard generators \(a_0,b_0\) take \(x=a_0\),
\(y=b_0a_0^{-1}\). In \(\Z H\) put
\begin{equation}\label{eq:conjugacy}
 D=1-2(1-y)x=1-2a_0+2b_0,\qquad
 D'=1-2x(1-y)=xDx^{-1}.
\end{equation}
Conjugation is unitary upstairs and on each finite regular
representation. In particular \(D'\) is the element of Shiwei
Chen \cite[\S6.1]{SChen} in the same abstract shear generators.
For a finite quotient \(Q\) write
\(C_Q=\coker(R_{D_Q}:\Z Q\to\Z Q)\).
The regular matrix is identity modulo two, even if coefficients
merge. Its determinant is odd and \(C_Q\) is finite of order
\(|\det R_{D_Q}|\), as in Kammeyer \cite[Proposition~15]{Kam}.
Thus \(\alpha_D=\beta_D\) on every such quotient.
For \(\Gamma=H,\ B=K,\ (D,3)\) the input \(Y\) of
Section~\ref{sec:realization} is Kammeyer's nilmanifold with a
two-sphere and three-cell \cite[Theorem~8, \S5.2]{Kam}. It has
noncontractible universal cover. Indeed the ring map to \(\F_3\)
taking \(x,z\) to \(1\) and \(y\) to \(-1\) kills \(D\), so
the universal cokernel in degree two is nonzero.

\subsection{The infinite value}
For \(R_D\) we need the integral \emph{including} zero, assigning
\(\log 0=-\infty\). Deninger's formula
\cite[(5)--(6) and Theorem~11(a), (44)]{Den}, for
\(1-a(y,z)x\) with \(a(y,z)=2(1-y)\), gives
\begin{equation}\label{eq:deninger}
 \int_{[0,\infty)}\log s\dd\mu_{R_D}(s)
   =\int_\T\left(\int_\T\log|2(1-\eta)|\dd\eta\right)^+
                \dd\zeta
   =\log 2 ,
\end{equation}
where \(x^+=\max\{x,0\}\). Deninger's central generator
\(y^{-1}x^{-1}yx\) is \(z^{-1}\) in our notation and the coefficient
is independent of that variable. The convention for right
multiplication was checked in Section~\ref{sec:realization}.
See also \cite[\S3 and \S5.2]{Kam}.

Finiteness in \eqref{eq:deninger} forces zero trace on the kernel
projection, hence zero kernel by faithfulness. The adjoint has
the same kernel dimension by the square singular-law identity.
Thus the image is dense. In particular the log determinant in
Proposition~\ref{prop:up} is \(a\). This use of the inclusive
integral is essential to the kernel assertion.

\subsection{The alternating finite quotients}
Use the chain of \cite[\S6.2]{SChen} with \(p=3\) and multiplier two.
For \(i\ge1\) put
\begin{equation}\label{eq:quotients}
 n_i=3^i,\qquad
 r_i=\begin{cases}
       n_i & i\ \text{odd},\\
       3n_i & i\ \text{even},
      \end{cases}
 \qquad
 Q_i=(C_{r_i}\times C_{n_i})\rtimes C_{n_i},
\end{equation}
where \(C_s\) denotes a cyclic group of order \(s\). The factors
are generated by \(y,z,x\), in that order, and \(x\) acts by the
shear above. This action is well defined since \(n_i\mid r_i\)
and the \(n_i\)-th power of the shear is trivial. Put
\[
 U_i=\ker(H\longrightarrow Q_i),\qquad q_i=|Q_i|=n_i^2r_i .
\]
The normal form gives
\(U_i=\langle y^{r_i},z^{n_i},x^{n_i}\rangle\).
Each coordinate order divides its successor. Although consecutive
\(r_i\) can agree, \(n_i\) always triples. Hence the \(U_i\)
descend strictly and intersect trivially.

\begin{proposition}\label{prop:finite}
For \(n=n_i\), \(r=r_i\),
\begin{equation}\label{eq:defect}
 \delta_i:=\frac{\log|C_{Q_i}|}{q_i}
   =\left(1-\frac{3n^2+1}{4nr}\right)\log 2
      +O\left(\frac{\log n}{\sqrt n}\right).
\end{equation}
In particular \(\delta_i\) tends to \((\log 2)/4\) for odd \(i\)
and to \(3(\log 2)/4\) for even \(i\).
\end{proposition}

\begin{proof}
For a positive integer \(s\) let \(\mu_s\) be the \(s\)-th roots
of unity. In the complex group algebra of \(\langle y,z\rangle\) in \(Q_i\)
choose a common right eigenbasis \(v_{\beta,\zeta}\) for \(y,z\)
with eigenvalues \((\beta,\zeta)\in\mu_r\times\mu_n\).
For each pair use the block with basis \(v_{\beta,\zeta}x^j\),
\(0\le j<n\). These blocks exhaust the regular representation
by the coset decomposition. Since \(x^jyx^{-j}=yz^j\), the action is
\[
  (v_{\beta,\zeta}x^j)(1-y)x
      =(1-\beta\zeta^j)v_{\beta,\zeta}x^{j+1},
\]
with return at \(x^n=1\). For \(d=\ord\zeta\) the determinant
of \(R_{D_{Q_i}}\) on this block equals
\begin{equation}\label{eq:block}
 \Delta_{\beta,\zeta}
    =1-2^n\prod_{j=0}^{n-1}(1-\beta\zeta^j)
    =1-2^n(1-\beta^d)^{n/d}.
\end{equation}
Indeed only the identity and the full cycle occur in the determinant
expansion, and the sign of the cycle times \((-1)^n\) is \(-1\).
This formula also covers zero weights. No determinant vanishes by
reduction modulo two.

For a fixed \(\zeta\) the product over \emph{all} \(\beta\in\mu_r\)
is a nonzero integer. The last expression in \eqref{eq:block} is
an integral polynomial in \(\beta\) independent of the choice of
\(\zeta\) of order \(d\), so the product is a Galois-invariant
algebraic integer. Hence
\[
 0\le\sum_{\beta\in\mu_r}\log|\Delta_{\beta,\zeta}|
       \le r\log(1+4^n).
\]
The lower bound is for the sum. Since \(n\) is a power of three,
all \(\zeta\) of order at most \(\sqrt n\) lie in the subgroup of
order \(3^{\lfloor i/2\rfloor}\). Together
they contribute \(O(n^{-1/2})\) after division by \(n^2r\)
(compare \cite[Appendix~J.5, pp.~40--41]{Epoch}).

If \(d>\sqrt n\), exactly \(d\) choices of \(\beta\) have
\(\beta^d=1\), since \(d\mid r\). They give \(\Delta_{\beta,\zeta}=1\).
For all other choices,
\[
  4/r\le 2\sin(\pi/r)\le |1-\beta^d|\le2 .
\]
Since \(r\le3n\), the log modulus of \(2^n(1-\beta^d)^{n/d}\)
is \(n\log 2+O(\sqrt n\log n)\), uniformly. Its modulus is eventually
at least two, so subtracting one changes the logarithm by at most
\(\log 2\). Restoring the main term for small orders costs only
\(O(n^{-1/2})\) after normalization. The fraction of pairs with a
zero weight is
\[
 \frac{1}{nr}\sum_{d\mid n}d\varphi(d)
   =\frac{1+\sum_{\nu=1}^i3^\nu(3^\nu-3^{\nu-1})}{nr}
   =\frac{3n^2+1}{4nr},
\]
where \(\varphi\) is Euler's totient. Summation of \eqref{eq:block}
now gives \eqref{eq:defect}.
\end{proof}

More generally let \(H(n)=\langle x^n,y^n,z^n\rangle\), the
kernel of coordinate reduction modulo \(n\). At the principal
levels \(r=n=p^i\) for a fixed odd prime \(p\), replace three by
\(p\) in the small-order argument and use
\[
        \sum_{d\mid n}d\varphi(d)=\frac{pn^2+1}{p+1}.
\]
It follows that
\begin{equation}\label{eq:principal}
   \frac{\log |C_{H/H(p^i)}|}{p^{3i}}\ \longrightarrow\
   \frac{a}{p+1}.
\end{equation}
See Ferudun \cite[Theorems~1--2]{Fer} and He--Jian
\cite[Theorem~1.4(i)]{HJdet}. The alternating quotients and both
determinant limits in Proposition~\ref{prop:finite} are exactly those
of \cite[\S6.2, p.~15]{SChen}.

\subsection{Which primes occur along the chain}\label{sec:primes}
For comparison we record the arbitrary-quotient estimate of
\cite[Theorem~D and \S\S6.1--6.2]{SChen}, see also
\cite[Theorem~3.1]{Gray}. In a finite quotient of \(H\) put
\(n=\ord z,\ r=\ord(y\bmod\langle z\rangle),\ y^r=z^s\),
\(g=\gcd(n,s)\) and \(h_y=\ord y\). Commuting with \(x\) gives
\(n\mid r\), and \(h_y=rn/g\). Define
\[
 \mathcal L(v)=v^{-2}\sum_{d\mid v}d\varphi(d)
       =\prod_{q^j\parallel v}\frac{q+q^{-2j}}{q+1}.
\]
For a central character of order \(d\mid n\) the \(r\) possible
values of \(\beta\) satisfy \(\beta^r=\zeta^s\). A zero weight
occurs for \(d\) choices if \(d\mid s\), and for none otherwise,
since \(d\mid r\). Thus the probability of a zero weight somewhere
on the orbit is
\[
 \wp=\frac1{nr}\sum_{d\mid g}d\varphi(d)
     =\frac{\mathcal L(g)}{h_y/g}\le \frac nr\,\mathcal L(n).
\]
Applying the cited estimate to \(D'\), with second polynomial
constant one and hence no simultaneous zeros, gives
\[
 \frac{\log |C_Q|}{|Q|}
      =a(1-\wp)+O\left(\frac{\tau(n)\log(2n)}n\right),
\]
where \(\tau\) counts divisors. This estimate allows an arbitrary
return phase. Only the explicitly computed special quotients are
needed for our examples.

Under refinement \(n\mid n'\), \(r\mid r'\), and
\(s'\equiv(r'/r)s\bmod n\), hence \(g\mid g'\).
On a descending residual chain \(n\to\infty\), the error tends
to zero and \(\mathcal L(g)\) decreases to a limit. The integers
\(h_y/g\) have subsequences either constant or tending to infinity
after further extraction. Thus at most countably many determinant
limits arise on one such chain.

In particular, let \(\mathcal S\) be the primes \(q\) dividing
the actual order \(n_i\) of the central image at some stage \(i\).
They then divide all later orders. If
\(\sum_{q\in\mathcal S}1/q=\infty\), the factor for each such prime
is eventually at most \(1-1/q+1/q^2\), so \(\mathcal L(n_i)\to0\).
The determinant limit is then \(a\). The availability of these
primes in the ambient group alone would be insufficient, as
\eqref{eq:principal} illustrates. Profinite cofinality in \(H\)
acquires every prime. The same conclusion holds for the restriction
of a profinitely cofinal chain to a retract \(H\), by pulling back
each finite-index normal subgroup under the retraction. More
generally this works whenever the induced profinite topology on
\(H\) is full.

\section{A chain cofinal among finite three-group quotients}\label{sec:chains}

Take \(\Gamma=H,\ B=K\) and the single entry \((D,3)\).
Write \(G=G_1,\ Z=Z_1\) for the group and space of
Section~\ref{sec:realization}. Proposition~\ref{prop:up} and
\eqref{eq:deninger} give det-\Lsq{}-acyclicity and
\(\rho^{(2)}(G)=-a\). Lemma~\ref{lem:resid} and
\eqref{eq:quotients} show that \(G\) is residually \(3\). The extra
cyclic factor of Proposition~\ref{prop:transfer} had order prime
to the old fibre order. To stay entirely within \(3\)-groups we
use the character \(\ell\) of \eqref{eq:height} on the actual
covered pair.

\subsection{The intersections with the deck group}
\begin{lemma}\label{lem:lift}
There are descending normal subgroups \(R_i\lhd G\) of \(3\)-power
index with \(R_i\cap H=U_i\), forming a residual chain cofinal among
finite \(3\)-group quotients. Writing \(\ell(R_i)=d_i\Z\) with
\(d_i>0\), one has \(d_i\mid d_{i+1}\), and for \(k\ge0\)
\begin{equation}\label{eq:cyclic}
 N(i,k)=R_i\cap\ell^{-1}(d_i3^k\Z)
\end{equation}
is normal in \(G\) with \(N(i,k)\cap H=U_i\) and
\([G:N(i,k)]=[G:R_i]3^k\).
\end{lemma}

\begin{proof}
Take
\[
 R_i=\pi^{-1}(U_i)\cap
 \bigcap_{\substack{M\lhd G,\ [G:M]=3^e\\0\le e\le i}}M .
\]
Finite generation of \(G\) makes this a finite intersection, since
there are only finitely many permutation representations of any
fixed degree. The diagonal quotient embeds in a product of finite
\(3\)-groups. The \(R_i\) descend, are cofinal as asserted and
have trivial intersection by Lemma~\ref{lem:resid}.

Every quotient of order \(3^e\), \(e\le i\), kills the three powers
\(y^{r_i},z^{n_i},x^{n_i}\) by Lagrange's theorem. Hence \(U_i\)
lies in every term, while \(\pi|_H=\mathrm{id}\) gives the reverse
inclusion on intersection with \(H\). This argument allows the
images of \(A_X\) and \(H\) in a finite quotient to intersect.

The map \(\ell\) is onto, so \(d_i\) divides \([G:R_i]\) and
nesting gives \(d_i\mid d_{i+1}\). The homomorphism
\(\ell|_{R_i}/d_i\) is onto \(\Z\). Reduction modulo \(3^k\)
gives index \(3^k\) in \(R_i\). Formula~\eqref{eq:cyclic} shows
normality in \(G\), and \(\ell|_H=0\) preserves the intersection.
\end{proof}

\subsection{Homology of the lifted torus diagram}

For \(B\le G\), denote by \(Z_B\) the connected cover of \(Z\)
and by \(\D_B\) the inverse image of \(\D\) there. The latter
is connected since \(\pi_1\D\to G\) is an isomorphism.
In this section all unlabeled homology is integral.
Fix \(i\), and abbreviate
\[
          R=R_i,\qquad \nu=3^k,\qquad N=N(i,k).
\]
The constants in estimates with subscript \(i\) may depend on this
entire finite stage.

\begin{proposition}\label{prop:small}
For each \(j\), as \(k\to\infty\) at fixed \(i\),
\[
 \rank H_j(\D_N)=O_i(1),\qquad
 \tau_j(\D_N)=O_i(\log(\nu+1)).
\]
\end{proposition}

\begin{proof}
Let \(E\to\D_R\) be the connected infinite cyclic cover for the
primitive character \(\chi=\ell|_R/d_i\), with deck generator \(u\).
Filter \(E\) by inverse images \(E_p\) of the skeleta of the
parameter space \(F\), beginning with \(E_{-1}=\varnothing\).

\smallskip
\noindent\emph{The lifted pairs.}
Pull a block \eqref{eq:flag} back first to the finite cover.
The resulting blocks have the form \(T'\times\Delta^p\) with
\(T'\) a connected finite cover of \(T_{\sigma_0}\). This is a
pullback along the characteristic map, so that identifications on
the boundary cause no ambiguity. Write \(b=|\sigma_0|\ge1\).
The lattice of \(T'\) has finite index in \(\Z^b\). It contains a
positive multiple of a coordinate vector, so the sum of coordinates
is nonzero on this lattice. Conjugation by a basepoint path and
division by \(d_i\) leave the restriction of \(\chi\) nonzero.
This is where using only nonempty faces in \(\D\) is essential.

If the image on this lattice is \(c\Z\), \(c>0\), then the pullback
to \(E\) has \(c\) components. Each component, with its attaching
part, is a pair
\begin{equation}\label{eq:pairs}
 (T''\times\Delta^p,T''\times\partial\Delta^p),\qquad
 T''=\R^b/\ker(\chi|_{\pi_1 T'})\cong\R\times(S^1)^{b-1}.
\end{equation}
Indeed the kernel is a lattice of rank \(b-1\) in its real span.
There are finitely many blocks at the fixed stage \(R\). Choose
\(h>0\) divisible by all their image indices \(c\). Then \(u^h\)
preserves every component and is translation by a vector \(v\)
on its torus cover, with the simplex coordinate unchanged.
On the pair \eqref{eq:pairs} the map
\[
             ([x],s)\longmapsto ([x+\theta v],s),
                         \qquad 0\le\theta\le1 ,
\]
is a homotopy of pairs from the identity to \(u^h\).
Cellular excision identifies \(H_j(E_p,E_{p-1})\) with the direct
sum of the corresponding \(H_{j-p}(T'')\). Thus the separate
homotopies suffice. They need no compatibility on different
attaching faces.

\smallskip
\noindent\emph{The action on integral homology.}
The relative groups are finitely generated over \(\Z\) and killed by
\(u^h-1\). By exactness, multiplying any class of \(H_j(E_p)\)
by \(u^h-1\) puts it in the image of \(H_j(E_{p-1})\).
Each \(H_j(E_p)\) is an extension of a subgroup of the relative group
by a quotient of the preceding group. Induction therefore gives
\begin{equation}\label{eq:nil}
 B_j:=H_j(E)\ \text{finitely generated over }\Z,\qquad
              (u^h-1)^{1+\dim F} B_j=0 .
\end{equation}
In particular no splitting of the filtration on homology is assumed.

As \(\D_N=E/\langle u^\nu\rangle\), its cellular chains are the
quotient of \(C_*(E)\) by \(u^\nu-1\). Multiplication by this element
is injective on the free \(\Z[u,u^{-1}]\)-chain modules. The
homology sequence of the resulting short exact sequence gives
\begin{equation}\label{eq:coinv}
 0\longrightarrow B_j/(u^\nu-1)B_j
  \longrightarrow H_j(\D_N)
  \longrightarrow\ker(u^\nu-1:B_{j-1}\to B_{j-1})
  \longrightarrow0 ,
\end{equation}
where \(B_{-1}=0\). Both outer ranks are bounded, and the right
term has torsion contained in the fixed group \(\Tor B_{j-1}\).

\smallskip
\noindent\emph{The integral estimate.}
Let \(P\) be the matrix of \(u\) on \(B_j/\Tor B_j\).
For \(\nu=ch+b'\), \(0\le b'<h\), equation~\eqref{eq:nil} gives
\[
             P^\nu=\sum_{s=0}^{\dim F}\binom cs(P^h-I)^sP^{b'} .
\]
All entries of \(P^\nu-I\) are polynomially bounded in \(\nu\).
By Smith normal form the torsion order of its cokernel is the
greatest common divisor of the minors of size \(\rank(P^\nu-I)\).
It is bounded by any nonzero such minor in absolute value, with
the empty minor equal to one at rank zero. The matrix size is
fixed, so this is a polynomial bound even at a drop in rank.

By right exactness of coinvariants the left term of \eqref{eq:coinv}
maps onto this cokernel with kernel an image of \(\Tor B_j\).
This costs at most the fixed factor \(|\Tor B_j|\). For any exact
sequence \(0\to A\to B\to C\to0\) of finitely generated abelian
groups, \(\Tor B\) maps into \(\Tor C\) with kernel \(\Tor A\).
Applying \(|\Tor B|\le|\Tor A|\,|\Tor C|\) to \eqref{eq:coinv}
proves the estimate.
\end{proof}

\subsection{The integral comparison}

A finite relative group need not supply the same amount of absolute
torsion. In the exact sequence
\[
       0\longrightarrow\Z\xrightarrow{\cdot e}\Z
       \longrightarrow\Z/e\Z\longrightarrow0
       \qquad(e\ge2)
\]
the entire order of the quotient is the index of the image between
free lattices. In our covers the number of relative summands grows, but
their common exponent stays fixed at a given \(i\).

\begin{proposition}\label{prop:comparison}
Keeping \(i\) fixed as above, put \(m=[G:N]/q_i\) and
\(e_i=\exp C_{Q_i}\), with exponent one for the trivial group.
Then
\begin{equation}\label{eq:loss}
\begin{aligned}
 \big|\tau_3(Z_N)-m\log|C_{Q_i}|\big|
 &\le \tau_3(\D_N)+\tau_2(\D_N)
              +\rank H_3(\D_N)\log e_i,\\
 \tau_j(Z_N)&\le \tau_j(\D_N)\qquad(j\ne3).
\end{aligned}
\end{equation}
The rational Betti numbers of \(Z_N\) and \(\D_N\) agree in every
degree.
\end{proposition}

\begin{proof}
The components over \(M_f\) correspond to the \(H\)-orbits on
\(N\backslash G\). As \(N\) is normal and \(N\cap H=U_i\), every
orbit has size \(q_i\). Each of the \(m\) components is a copy of
\((M_f)_{U_i}\) with exactly one free end \(F_{U_i}\), since
\(\pi_1F\to\pi_1M_f\) is an isomorphism. Thus excision in
\eqref{eq:pushout} and Lemma~\ref{lem:pair}, with the injective finite
multiplier \(R_{D_{Q_i}}\), give
\[
 H_j(Z_N,\D_N)\cong
   \begin{cases}
     C=C_{Q_i}^{\oplus m} & j=3,\\
     0 & j\ne3 .
   \end{cases}
\]
Write \(P_j=H_j(\D_N)\) and \(V_j=H_j(Z_N)\).
The inclusion induces isomorphisms away from degrees two and
three, and the remaining sequence is
\begin{equation}\label{eq:les}
 0\longrightarrow P_3\longrightarrow V_3\longrightarrow C
   \xrightarrow{\partial}P_2\longrightarrow V_2\longrightarrow0.
\end{equation}
This proves the statement about ranks. For \(I=\im\partial\)
we have \(I\subseteq\Tor P_2\), so
\[
           |\Tor V_2|=|\Tor P_2|/|I|.
\]

Identify \(P_3\) with its image and set
\[
              J=|V_3/(P_3+\Tor V_3)|.
\]
By \eqref{eq:les} the group of order \(J\) is a quotient of
\(V_3/P_3\cong\ker\partial\), hence killed by \(e_i\).
It is also a quotient of the free abelian group \(V_3/\Tor V_3\),
whose rank equals that of \(P_3\). It follows that
\begin{equation}\label{eq:index}
  1\le J\le e_i^{\rank P_3},\qquad
  |\Tor V_3|=\frac{|\Tor P_3|\,|C_{Q_i}|^m}{|I|J}.
\end{equation}
For the equality, the image of \(\Tor V_3\) in \(V_3/P_3\)
has order \(|\Tor V_3|/|\Tor P_3|\), since
\(P_3\cap\Tor V_3=\Tor P_3\). Its index in that group is \(J\),
while the order of the group is \(|C_{Q_i}|^m/|I|\).
Taking logarithms and using \(|I|\le|\Tor P_2|\) proves
\eqref{eq:loss}.
\end{proof}

The index \(J\) explains a limitation of the determinant argument
in Section~\ref{sec:primes}. The same exact sequence and index
formula hold for an arbitrary finite-index normal \(N\lhd G_1\)
with \(Q=H/(H\cap N)\), \(m=I_N/|Q|\) and \(C=C_Q^{\oplus m}\).
There are always bounds
\[
                 J\le |C|,\qquad
                 J\le(\exp C)^{\rank P_3}.
\]
The cofinal determinant estimate by itself supplies no estimate
\(\log J=o(I_N)\). Whether this loss is negligible on every
fully cofinal chain in \(G_1\) remains open here.

\subsection{Cellular torsion of the same covers}
\begin{proposition}\label{prop:twists}
At fixed \(R=R_i\) and \(\nu=3^k\),
\[
       \rho(C_*(Z_N;\R))=-\nu[G:R]\delta_i+O_i(\log(2\nu)).
\]
\end{proposition}

\begin{proof}
The primitive character \(\lambda=\ell|_R/d_i\) gives this cyclic
cover of \(Z_R\). After complexification the orthonormal character
basis on the \(\nu\) lifts of each cell gives the orthogonal sum
of the complexes of \(Z_R\) twisted by \(\omega^\lambda\),
\(\omega^\nu=1\). Complexification preserves singular values and
the same normalized transform is used in every degree.

On the components over \(M_f\) these local systems are trivial,
since the loops come from conjugates of \(H\) and \(\ell|_H=0\).
The trivializations change bases by unit phases. Each relative
twisted complex of the whole pair is acyclic, and by
\eqref{eq:split} and \eqref{eq:reg} contributes
\(-[G:R]\delta_i\). Indeed there are \([G:R]/q_i\) cones, each
with only the finite integral cokernel in degree three.

Filter \(\D_R\) by the flag dimension. In each of the finitely
many torus covers \(T'\) in this filtration, fix a lattice basis
and let \(h_j\) be the values of \(\lambda\) there. At least one
is nonzero. Exclude the finite union of root sets
\(\omega^{h_j}=1\) over the nonzero \(h_j\) in every block.
For all remaining characters the twisted torus complexes are
acyclic. In product cells they are tensor products of circle
complexes with differentials \(\omega^{h_j}-1\), suspended by
the dimension of the flag. A nonzero differential in one factor
contracts the product. For torus rank at least two the torsion is
zero by the zero Euler characteristic of the other factors, as
one also sees by filtering by their cellular degrees. In rank one
it is \(\log|1-\omega^{h_1}|\) times the flag sign.

Changing from the lifted cells to product cells in the torus
calculation costs zero. The comparison cone over its lattice
group ring is contractible. The odd determinant of the differential
plus contraction is a unit in an integral Laurent polynomial ring,
hence a signed monomial and of modulus one at a unitary character.
For the nonexcluded characters the based filtration and the pair
therefore add torsions without a homology term.

For each fixed \(h\ne0\) let \(g=\gcd(\nu,|h|)\). Then
\[
 \prod_{\substack{\omega^\nu=1\\ \omega^h\ne1}}
 |1-\omega^h|=(\nu/g)^g .
\]
This follows by the \(g\)-to-one power map and differentiation
at one of the polynomial for the \((\nu/g)\)-th roots. Omitting
further excluded characters costs \(O_i(1)\) in the logarithm,
since the excluded set is fixed. For that set use the whole
twisted complexes of \(Z_R\), a finite family of fixed matrices.
Their log torsions with zero singular values omitted are bounded
at this stage. Restoring their share of the relative main term
also costs \(O_i(1)\). Summing proves the formula.
\end{proof}

\subsection{The diagonal choice}
By Proposition~\ref{prop:aspherical}, \(Z_N\) computes the homology
of \(N\). Combining Propositions~\ref{prop:small} and
\ref{prop:comparison}, and using \([G:N]=[G:R_i]\nu\), gives
\begin{equation}\label{eq:diag}
\begin{aligned}
 \frac{\tau_j(N(i,k))}{[G:N(i,k)]}
     &=\mathbf 1_{\{j=3\}}\delta_i
         +O_i\left(\frac{\log(\nu+1)}{\nu}\right),\\
 \frac{b_j(N(i,k);\Q)}{[G:N(i,k)]}
     &=O_i(1/\nu).
\end{aligned}
\end{equation}
The exponent \(e_i\) may grow with \(i\). In \eqref{eq:diag}
it is fixed before \(\nu=3^k\) tends to infinity.

Start with \(k_0=0\), \(N_0=G\). For each \(i\ge1\) choose
\(k_i>k_{i-1}\) so that both errors in \eqref{eq:diag} and the error
in \(C_Z(N(i,k_i))+\delta_i\) from Proposition~\ref{prop:twists} have
absolute value at most \(1/i\) for \(0\le j\le\dim Z\).
There are only finitely many requirements at this stage.
Set \(N_i=N(i,k_i)\). The nesting of \(R_i\) and the divisibility
\(d_i3^{k_i}\mid d_{i+1}3^{k_{i+1}}\) give nesting of \(N_i\).
Strictness follows on intersection with \(H\). Lemma~\ref{lem:lift}
gives normality, residuality and cofinality among finite \(3\)-group
quotients. On the other hand \(\ell(N_i)=d_i3^{k_i}\Z\) has odd
index in \(\Z\), so reduction of \(\ell\) modulo two never factors
through \(G/N_i\).

Thus Proposition~\ref{prop:finite} gives \eqref{eq:main} for
both statistics simultaneously. The integral representation in
Section~\ref{sec:reflection} completes Theorem~\ref{thm:main}.

\subsection{A mixed-prime variant in degree five}
There is a second integral linear example with the limits in
\eqref{eq:main} in homology degree five in place of three, on a
mixed-prime normal residual chain. Use \((D',5)\) over \(H\).
Proposition~\ref{prop:up} gives the same negative sign as before.
Use the same \(U_i\) in \(H\) and \eqref{eq:product} as follows.
In the Artin group of \(U_i\backslash X\) intersect the kernels of
all homomorphisms to the symmetric group on \(i\) letters.
The resulting characteristic quotient is finite and carries the
\(H/U_i\)-action. Each nonidentity fibre word survives eventually.
Its support is eventually induced as in Lemma~\ref{lem:resid},
and a fixed separating permutation representation of its support
group extends by the retraction and by adding fixed letters.

Take the simultaneous image \(B_0\) with the preceding entire
fibre image, including its cyclic factor. Its action still factors
through \(H/U_i\) by nesting. Take \(m>i\) prime to \(b\).
The kernels descend, strictly by intersection with \(H\), and
the two separation arguments give residuality. Since \(D'\) is
conjugate to \(D\) by \eqref{eq:conjugacy}, \(\epsilon=0\) and
\(\alpha=\beta=\delta_i\). Proposition~\ref{prop:transfer} proves
the asserted limits, uniformly in the retained fibre images.
The deck restrictions still miss the quotient given by the
\(x\)-coordinate modulo two.

\section{Restricting finite quotients of a Heisenberg subgroup}
\label{sec:prime}

The retract in Theorem~\ref{thm:main} retains every congruence of
\(H\). We now place \(H\) in a larger acting group. Kammeyer
\cite[Theorem~30]{Kam} already forces principal \(3\)-power
restrictions in every finite quotient, by Wilson's embedding of
\(\SLthree(\Z_{(3)})\) in a two-generated residually finite
group. This gives infinite determinant \(2\) and finite normalized
determinants at most \(5^{1/3}\). We need a host with a finite
classifying space and a choice of exact levels.

\begin{proposition}\label{prop:lock}
For every odd prime \(p\) there is a residually finite group
\(\Gamma_p\) of type \(F\) containing \(H\) such that
\begin{equation}\label{eq:restriction}
 \{N\cap H:N\lhd\Gamma_p,\ [\Gamma_p:N]<\infty\}
     =\{H(p^i):i\ge0\}.
\end{equation}
\end{proposition}

\begin{proof}
Use the two vertex groups \(H\) and
\[
 V=\Z^2\rtimes F(u,v),\qquad
 u\longmapsto U=\begin{pmatrix}1&p\\0&1\end{pmatrix},
 \qquad v\longmapsto V_0=\begin{pmatrix}1&0\\p&1\end{pmatrix}.
\]
The matrices act on columns with basis \(e_1,e_2\). In the following
graph of groups each cyclic edge identifies the indicated generators.
\begin{itemize}
\item The tree edge joins \(z\) to \(u\).
\item At \(H\) put three loops from \(z\) to \(x,y,xy\), respectively.
\item At \(V\) put two loops from \(u\) to \(e_1,e_2\).
\item A further loop at \(V\) has edge group \(F(u,v)\). Its maps
into the free complement are the identity and
\(\theta(u)=uv,\ \theta(v)=v\).
\end{itemize}
Each loop has its own stable letter. The last letter need only
implement \(\theta\) on the complement. Let \(\Gamma_p\) be the
fundamental group. We use the graph-of-groups normal form and
Bass--Serre tree \cite[Chapter~I, \S5]{Serre}, see also
\cite[Theorem~9.1]{Manning}. In particular both
vertices embed.

A finite classifying space is obtained by taking the nilmanifold
\(K\) and the torus bundle over a two-petal rose with the displayed
monodromies. Pulling the latter back to the tree gives a trivial
torus bundle, so it is aspherical. Use circles and a rose for the
edges and double mapping cylinders for their maps. In the universal
cover the vertex and edge spaces are contractible, arranged over
the Bass--Serre tree by injectivity of the edge maps. The union
over a finite subtree is contractible by successive homotopy
pushouts. Every sphere has image in a finite subcomplex, so the
whole universal cover is contractible.

\smallskip
\noindent\emph{Necessity.}
In every finite image the orders of \(z,x,y,xy,u,e_1,e_2\)
coincide, say with \(n\). Since
\((xy)^n=x^ny^nz^{-\binom n2}\), we have \(n\mid\binom n2\),
so \(n\) is odd. Commuting a kernel element \(x^i y^j z^k\)
with \(x\) and \(y\) gives \(n\mid i,j\), whence \(n\mid k\).
Conversely the three divisibilities suffice. Thus the kernel
on \(H\) is \(H(n)\).

If a prime \(q\ne p\) divides \(n\), the lattice image \(E_0\)
has exponent \(n\), and \(E_0/qE_0\) is a nonzero equivariant
quotient of \(\F_q^2\). The two shears have distinct unique
invariant lines since \(p\ne0\bmod q\). The quotient must be the
full plane. The free loop makes \(uv^k\) conjugate to \(u\) for
every integer \(k\). This element belongs to \(V\) and acts on the
plane by
\[
              UV_0^k=\begin{pmatrix}1+kp^2&p\\kp&1\end{pmatrix}.
\]
Its order must divide the odd integer \(n\). Choosing
\(kp^2\equiv-4\bmod q\) gives trace \(-2\) and determinant one.
A nonzero eigenvector with eigenvalue \(-1\) contradicts odd order
in odd characteristic. This proves \(n=p^i\), allowing \(i=0\).

\smallskip
\noindent\emph{Realizing the levels.}
For \(i\ge1\) let \(B_i\) be the quotient of the free group
\(F(u,v)\) by the intersection of all kernels of homomorphisms
to \(p\)-groups of order at most \(p^{4i}\) and exponent dividing
\(p^i\). There are finitely many targets up to isomorphism and
finitely many maps to each. This is a characteristic finite
\(p\)-quotient, and the two generators have order \(p^i\) by the
cyclic quotients. The action modulo \(p^i\) factors through \(B_i\).
Indeed the matrix image lies in the kernel of reduction modulo
\(p\), of size at most \(p^{4(i-1)}\) and exponent dividing
\(p^{i-1}\), since a \(p\)-th power increases congruence depth by
at least one.

These quotients separate the free group. In the real projective
coordinate \(s\) equal to the first coordinate divided by the
second, \(U^m\) adds \(mp\) to \(s\), and \(V_0^m\) adds \(mp\)
to \(1/s\). For \(m\ne0\) the first sends \(|s|<1\) into
\(|s|>1\) and the second does the reverse. Starting from \(1\)
the first applied syllable already enters the indicated strict
region since \(p\ge3\). A nonempty reduced alternating word
cannot return \(1\) to itself. A nonidentity integral matrix
survives all sufficiently high reductions.

Now use vertices \(H/H(p^i)\) and \((\Z/p^i)^2\rtimes B_i\),
cyclic edges \(C_{p^i}\) and free edge \(B_i\). All edge maps
are injective. The order of \(xy\) is \(p^i\) by oddness and
projection to an axis, and \(\theta\) descends with its inverse.
The resulting graph of finite groups has a finite quotient
injective on the vertices. On a set of size a common multiple
of the two vertex orders, use disjoint regular actions. Match
the tree edge by conjugating one action. The two restrictions at
each loop are free actions of the same finite edge group, with
the same number of orbits. An intertwining permutation supplies
the corresponding stable letter. This proves attainment, with the
trivial quotient giving \(i=0\).

The kernel of this permutation action of the graph of finite
groups meets every conjugate vertex group trivially. It acts freely
on the tree, hence is free of finite index. The graph group is
therefore residually finite, by residual finiteness of free groups
and taking a finite-index core.

\smallskip
\noindent\emph{Separating reduced words.}
For a fixed reduced graph word, only finitely many possible
backtracks require an edge nonmembership test. At \(H\) the axes
are recognized by the two omitted coordinates. In \(x^a y^b z^c\)
coordinates the subgroup generated by \(xy\) is characterized by
\(a=b,\ 2c=-a(a-1)\), also modulo \(p^i\) by oddness. A failed
equality stays failed at high levels.

At \(V\), write an element as \((w,f)\) with lattice and free
coordinates. The free edge on either side tests \(w=0\).
A lattice axis tests \(f=1\) and the vanishing of the other
coordinate. For \(\langle u\rangle\) one needs \(w=0\) and
\(f\in\langle u\rangle\). If the latter fails then \([f,u]\ne1\)
by the centralizer of a basis element in a free group. That
commutator survives eventually, which excludes membership in
the finite image without needing its full centralizer.

Thus a reduced word of positive length stays reduced at all high
levels, and a nonidentity vertex word survives by the vertex
quotients. A further finite quotient of the graph of finite groups
separates the resulting nonidentity element. This proves residual
finiteness of \(\Gamma_p\).
\end{proof}

In particular \(H\) is not a virtual retract of \(\Gamma_p\).
A retraction from a finite-index subgroup containing \(H\) would
impose each finite \(H\)-constraint by pullback and passage to a
finite-index core, contradicting the missing axis congruences at
primes other than \(p\).

\section{An integral bound on every normal residual chain}
\label{sec:all}

We first prove an estimate for the diagram \(\D\) of
Section~\ref{sec:realization} with general acting group \(\Gamma\).
We need it even when the cover has no description by
\eqref{eq:product}. The cancellation below is related to the
rebuilding arguments in Okun--Schreve \cite[\S2]{OS} and
Ab\'ert--Bergeron--Fr\k{a}czyk--Gaboriau
\cite[Proposition~4.2]{ABFG}.

\begin{lemma}\label{lem:all}
For \(N\lhd G\) of finite index let \(l\) be the least of the
orders of the Artin generators in \(G/N\). For the inverse
image \(\D_N\) of the diagram,
\begin{equation}\label{eq:all}
       b_j(\D_N)=O(I_N/l),\qquad
       \tau_j(\D_N)=O(I_N\log(2l)/l).
\end{equation}
Along every normal residual chain \(l\to\infty\).
\end{lemma}

\begin{proof}
Only finitely many vertex orbits have to be tested. The generators
have infinite order and the finite orders increase by divisibility,
proving the last assertion.

Over the interior of a flag \(\sigma_0<\cdots<\sigma_f\), the
bases consist of sheet labels and subsets of the torus coordinates
of \(\sigma_0\). Use common paths to the torus origin throughout a
block. Deleting a coordinate in the torus boundary gives a signed
difference of its permutation and the identity. Flag-boundary
terms strictly lower \(f\), also on deleting the initial face.
Choose one distinguished coordinate of \(\sigma_0\) per flag.
Its cycles on sheets have length \(L'\ge l\) by normality.

Cut each ordered cycle of length \(L'=tl+u,\ 0\le u<l\), into
\(t-1\) strings of length \(l\) and one of length \(l+u\).
For each fixed subset of the other directions, mark as sources
the cells containing the distinguished coordinate whose edge is
internal to a string. Mark as targets the cells without that
coordinate at every vertex of the string except the first. The
marks are disjoint. In a fixed flag deleting a different torus
coordinate retains the distinguished one and has zero projection
to the targets.

Consequently the boundary from sources projected to targets in
the next lower degree is \(D_0+F_0\), where \(D_0\) consists of
signed path incidence matrices with the first row deleted, and
\(F_0\) strictly lowers flag dimension. The path blocks are
unimodular with inverse column sum norm at most \(2l\), since
their inverses sum along subpaths. The empty blocks pose no
condition. The maximum absolute column sum of \(F_0\) is bounded
independently of \(N\). For \(c_0=\dim F\) the full inverse
\[
             \sum_{k=0}^{c_0}(-D_0^{-1}F_0)^k D_0^{-1}
\]
is integral with column sum norm \(O((2l)^{c_0+1})\).

Let \(S_j\) be the source span in degree \(j\). The groups
\(S_j+dS_{j+1}\) form a contractible subcomplex. Indeed the sums
are direct by target projection, and \(d:S_j\to dS_j\) is an
isomorphism. The quotient has the unmarked cells as an integral
basis. To project, subtract the boundary of the source determined
by the inverse above to eliminate target coordinates, then discard
the sources. The new boundary column norms are therefore bounded
by a fixed polynomial in \(2l\). Precisely one vertex and one
outgoing edge per string and other-coordinate subset remain.
The total rank is \(O(I_N/l)\). Smith form and Hadamard's bound on
nonzero maximal-rank minors of incoming boundaries now give
\eqref{eq:all}. The common string scale avoids any dependence on
the ratio of the largest to the smallest generator order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Use the single block \((D,3)\) over \(\Gamma_3\), supported in
its embedded \(H\). This defines \(G_U,Z_U\). Residual finiteness
and the infinite invariant follow from Lemma~\ref{lem:resid},
Proposition~\ref{prop:up} and \eqref{eq:deninger}. For any finite-index
normal subgroup \(N\) put \(U=N\cap\Gamma_3,\ h=[\Gamma_3:U]\).
Normality gives \(I_N/h\) copies of the relative pair over the
\(U\)-cover by the \(\Gamma_3\)-orbits on sheets, each with a
single free end. Its only homology is the finite
\(\coker D_U\) in degree three, by \eqref{eq:split}. The same
exact sequence as \eqref{eq:les} applies to their direct sum.
In particular
\[
 0\le\tau_3(N)\le\tau_3(\D_N)+I_N\alpha_D,\qquad
 0\le\tau_j(N)\le\tau_j(\D_N)\quad(j\ne3).
\]
In degree two the quotient is by a finite subgroup. In degree three
the free-lattice index of \eqref{eq:index} can only decrease the
upper bound. Here no control on its logarithm is required.

By \eqref{eq:restriction} the image of \(H\) is principal at
\(3^i\), and the central orders tend to infinity along any normal
residual chain. Coset repetition and \eqref{eq:principal} give
\(\alpha_D\to a/4\). Lemma~\ref{lem:all} proves
\eqref{eq:uniform} and the degreewise assertion.

For attainment impose the successive kernels \(M\) of
Section~\ref{sec:constraint}, taking \(m\) tending to infinity.
Intersect \(M\cap\Gamma_3\) with a finite quotient kernel of
Proposition~\ref{prop:lock} at a strictly higher principal level
than the restriction of \(M\). The intersection on \(H\) is
precisely the new level. This ensures strict descent, and
\eqref{eq:transfer} with \(\epsilon=0\) gives
\((T,C_{Z_U})\to(-a/4,-a/4)\) on this profinitely cofinal chain.
The same proof with \(\Gamma_p\) gives \(1/(p+1)\) in place
of \(1/4\) for any odd prime \(p\).
\end{proof}

\section{A singular multiplier on two Heisenberg factors}
\label{sec:mixed}

The single multiplier \(D\) is nonsingular in every finite image.
We now give a calculation in which the rank defect is small after
normalization, yet the integral and cellular answers can differ
by a positive constant. In \(H\times H\) label the copies by
\(3,5\) and put
\begin{equation}\label{eq:mixed}
 t=x_3x_5,\qquad P=2(1-y_3),\qquad Q=1-y_5,\qquad A=Q-Pt .
\end{equation}
For \(r=3^i,\ s=5^j\), take the product of the two principal
quotients at \(r,s\). Use the quantities of \eqref{eq:coeff}
for this single block, denoting normalized nullity by
\(\epsilon_A\). Put \(u_+=\max\{u,0\}\) and define
\begin{equation}\label{eq:series}
 \begin{aligned}
 (f(R),g(R))&=\sum_{k,l\ge0}w_{kl}
      \big((1-1/X_{kl})_+,\,\min(1,X_{kl})\big),\\
 w_{kl}&=\tfrac23\,3^{-2k}\tfrac45\,5^{-2l},\qquad
 X_{kl}=R\,5^l/3^k,\qquad R>0 .
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:mixed}
The infinite right multiplier \(R_A\) is injective with dense
image and log determinant \(a\). We have
\(\epsilon_A\le1/r+1/s\). If \(i,j\to\infty\) and
\(r/s\to R\in(0,\infty)\), then
\begin{equation}\label{eq:two}
 \frac{\alpha_A}{a}\ \longrightarrow\ \tfrac14+f(R),\qquad
 \frac{\beta_A}{a}\ \longrightarrow\ \tfrac14+g(R).
\end{equation}
\end{proposition}

We first compute the infinite value, separate the nonsingular
part in finite quotients and determine which minors can occur on
the singular part. Section~\ref{sec:minors} then evaluates the two
different functions of these minors.

\subsection{The infinite determinant}
The subgroup generated by \(y_3,z_3,y_5,z_5,t\) is
\(\Z^4\rtimes\Z\) with a shear on each pair. This follows from
the normal forms in the two factors, since a power of \(t\) has
equal exponents on the two \(x\)-coordinates. Fourier transform
on the abelian subgroup gives the columns
\begin{equation}\label{eq:fibre}
 Q_h e_h-P_h e_{h+1},\qquad
 P_h=2(1-\eta_3\zeta_3^h),\qquad Q_h=1-\eta_5\zeta_5^h,
 \quad h\in\Z ,
\end{equation}
with four independent Haar phases. Indeed \(t^h y_p t^{-h}
=y_p z_p^h\). By character orthogonality the group trace of a
polynomial of the Gram operator is the expectation of its diagonal
entry at zero. The process is stationary, by multiplying each
\(\eta_p\) by a power of \(\zeta_p\). At distinct sites \(h,h'\)
the evaluated phase pairs are independent in pairs. On each
two-torus the map to \((\eta\zeta^h,\eta\zeta^{h'})\) is a
surjective homomorphism of determinant \(h'-h\ne0\), so it sends
Haar measure to product Haar measure. We will only use this
pairwise independence.

We apply the rectangular compression argument of
\cite[\S5.1]{SChen} with the two phase pairs. Use input sites
\(0,\ldots,n-1\) and all \(n+1\) output sites. The finite Gram
matrix \(B_n\) is the principal compression of the infinite Gram
matrix \(B\) on this fibre. Deleting row \(b\) in the rectangular
matrix gives one product, with choices \(Q_h\) for \(h<b\)
and \(-P_h\) thereafter. Hence by Cauchy--Binet, almost surely,
\[
 \det B_n=\prod_{h<n,\ h\ge0}|P_h|^2
            \sum_{b=0}^n \exp(2S_b),\qquad
 S_b=\sum_{h=0}^{b-1}(\log|Q_h|-\log|P_h|).
\]
Both logs have finite second moment by the logarithmic singularity
of the chord. The increments of \(S_b\) have mean \(-a\).
After centering, pad the sequence with zeros to the next power
of two. At each dyadic scale the sum of the second moments of the
sums on the partition intervals is \(O(n)\), by orthogonality.
Thus the expected maximum absolute interval sum at one scale is
\(O(\sqrt n)\), by the Euclidean norm. Any prefix takes at most
one such interval per scale and the negative drift only lowers
its sum. Including the empty prefix gives
\[
 0\le \frac{\E\log\det B_n}{2n}-a
 \le \frac{\E\max_{0\le b\le n}S_b}{n}
       +\frac{\log(n+1)}{2n}
 =O\left(\frac{\log(2n)}{\sqrt n}\right).
\]

For each fixed moment only boundedly many boundary sites differ
from the infinite calculation, by finite propagation. Stationarity
and the norm bound \(6\) on the original operator give weak
convergence of the expected normalized Gram laws to the group
trace law. Clipping \(\log\) from below, passing to the limit and
then removing the clipping gives an infinite inclusive log
determinant at least \(a\), with the Gram factor \(1/2\).

For the other direction let \(\Pi\) project onto the \(n\)
input sites. For \(\delta>0,\ v\ge0\) the Schur complement gives,
on their span,
\[
 \Pi(B+\delta+v)^{-1}\Pi\ \ge\ (B_n+\delta+v)^{-1}.
\]
Integrating in the resolvent formula
\(\log x=\int_0^\infty((1+v)^{-1}-(x+v)^{-1})\dd v\)
gives \(\log(B_n+\delta)\ge\Pi\log(B+\delta)\Pi\).
Take expected normalized traces and use stationarity on the
right. With \(n\) fixed let \(\delta\downarrow0\) by monotone
convergence after subtraction from a common upper bound. Then
let \(n\to\infty\). The infinite inclusive log determinant is at
most \(a\). Equality proves injectivity and density of the image
as in \eqref{eq:deninger}.

\subsection{Cyclic character blocks}
Put
\[
       L_0=rs,\qquad b_*=r^2s^2,\qquad n_*=L_0 b_* .
\]
In the finite quotient \(t\) generates the entire product of the
two shift groups, since \(r,s\) are coprime. The abelian
subgroup on the two \(y,z\) pairs has order \(b_*\). For each
character take its right eigenvector and translate by \(t^h\)
for \(0\le h<L_0\). These vectors lie on different cosets even
when the character orbit is shorter. This gives \(b_*\) blocks
of length \(L_0\) in the regular matrix \(M\) of size \(n_*\).
The columns are \eqref{eq:fibre} with cyclic indices. Now
\(\eta_3,\zeta_3\) are independent uniform \(r\)-th roots, and
\(\eta_5,\zeta_5\) independent uniform \(s\)-th roots, independent
of the first pair.

Write \(d=\ord\zeta_3,\ e=\ord\zeta_5\). We say there is a
\(P\)-zero if some \(P_h=0\), and similarly for \(Q\). Given
\(d,e\), the two events have probabilities \(d/r,e/s\) and are
independent. A zero removes exactly one residue class of edges
modulo the corresponding order. The determinant of a block is
\begin{equation}\label{eq:Delta}
 \Delta=(1-\eta_5^e)^{L_0/e}
                  -2^{L_0}(1-\eta_3^d)^{L_0/d}.
\end{equation}
If there is no \(Q\)-zero, the first term is a unit at every
prime over two. Indeed for a nonidentity root \(\omega\) of odd
order \(v\), the factor \(1-\omega\) divides the product of all
\(1-\xi\) over nonidentity \(v\)-th roots, which equals \(v\).
The second term is divisible by two. If only the first term is
zero the second is nonzero. Thus singularity is equivalent to
having both types of zeros.

\subsection{Maximum matchings}
For a singular block \(\chi\) consider the bipartite graph of
rows and columns, with edges in cyclic order
\[
             \ldots,Q_h,P_h,Q_{h+1},P_{h+1},\ldots .
\]
After removing the zero edges we have disjoint paths, allowing
isolated vertices. A nonzero square minor comes from a unique
perfect matching on its selected vertices. Two different ones
would have a cycle in their symmetric difference. Conversely,
a matching on its endpoints gives a nonzero minor. Thus the rank
is the maximum matching size and all nonzero rank-size minors
are signed monomials. Write \(k_\chi\) for the corank and \(k_*\)
for the sum of the coranks, putting \(k_\chi=0\) on nonsingular
blocks. Deleting edges costs at most one unit of maximum matching
size per edge, starting from a perfect matching of the cycle.
By sitewise uniformity the numbers removed over all characters
are \(n_*/r,n_*/s\). Consequently
\begin{equation}\label{eq:rank}
               \epsilon_A=k_*/n_*\le1/r+1/s .
\end{equation}

\begin{lemma}\label{lem:match}
On a singular block the least and greatest numbers of \(P\)-edges
in a maximum matching are
\begin{equation}\label{eq:extrema}
       L_0(1-e/d)_+,\qquad L_0\min(1,d/e)-k_\chi .
\end{equation}
\end{lemma}

\begin{proof}
Each component must be maximized. Two consecutive deleted
\(Q\)-edges with no intervening deletion enclose \(2e-1\) edges,
starting and ending with \(P\). Their path forces all \(e\)
\(P\)-edges. A pair of consecutive \(P\)-deletions with no
intervening deletion forces \(d\) \(Q\)-edges. Different types
of consecutive cuts leave an even number of edges. Either
alternating matching is maximum, also when the path has no edges.

Between \(Q\)-deletions at \(h,h+e\), the \(P\)-indices
\(h,\ldots,h+e-1\) must avoid the deleted residue modulo \(d\)
to force the \(e\) edges. Of the \(L_0/e\) starts the residues
modulo \(d\) are uniform since \((d,e)=1\). The good fraction
is \((d-e)_+/d\). This gives the first count. For \(P\)-deletions
at \(h,h+d\) the \(Q\)-indices are \(h+1,\ldots,h+d\), giving
minimum \(Q\)-count \(L_0(1-d/e)_+\). Subtract it from the rank
\(L_0-k_\chi\) for the second count.
\end{proof}

For example \(d=e=1\) leaves no edges, and the corank term makes
both counts zero. At \(L_0=15,\ d=3,\ e=5\), two uninterrupted
intervals between \(P\)-deletions force six \(Q\)-edges.
There are no uninterrupted intervals between \(Q\)-deletions,
and six mixed intervals give six surplus vertices. The rank is
twelve and the extreme \(P\)-counts are zero and six.

\subsection{The nonsingular contribution}
Let \(\Delta_0\) be the product of \eqref{eq:Delta} on nonsingular
blocks, with empty product one. It is a nonzero rational integer
by Galois invariance. We claim
\begin{equation}\label{eq:baseline}
           n_*^{-1}\log|\Delta_0|\ \longrightarrow\ a/4 .
\end{equation}
The orders with \(d\le\sqrt r\) or \(e\le\sqrt s\) have total
mass \(O(r^{-1/2}+s^{-1/2})\) by the prime powers. Their nonsingular
part is Galois stable. Its determinant product is a nonzero integer
whose log modulus lies between zero and the number of those blocks
times \(L_0\log6\). Its contribution is negligible.

For the remaining orders, root spacing gives log modulus per site
\(O(\log(2s)/e)\) for a nonzero first term and
\(a+O(\log(2r)/d)\) for a nonzero second term in \eqref{eq:Delta}.
Without a \(P\)-zero the second dominates exponentially, even if
the first vanishes. With only a \(P\)-zero the log per site is
\(o(1)\). The probability of a \(P\)-zero is
\(r^{-2}\sum_{d\mid r}d\varphi(d)\to3/4\). This proves
\eqref{eq:baseline}. As in Proposition~\ref{prop:finite}, the
exceptional estimate is on a product and needs no lower bound
on individual log moduli.

\section{Two statistics of the maximal minors}\label{sec:minors}

We continue the proof of Proposition~\ref{prop:mixed}. Let
\(P_{\min},P_{\max}\) be the sums of the first and second counts
in \eqref{eq:extrema} over all singular blocks. We will prove
\begin{equation}\label{eq:both}
\begin{aligned}
 \log|\Tor\coker M|&=\log|\Delta_0|+a P_{\min}+o(n_*),\\
 \log\fk M&=\log|\Delta_0|+a P_{\max}+o(n_*).
\end{aligned}
\end{equation}
Here and below the estimates hold along a sequence with \(r/s\)
tending to a fixed positive finite number.

\subsection{The change of lattice}
Let \(\mathcal O\) be the ring of integers of the field of
\(L_0\)-th roots of unity. Write \(M'=S^{-1}MS\) for the character
block form, using the unnormalized character matrix at each site
and permutations of bases. Thus \(S\) has entries in \(\mathcal O\)
and \(S^{-1}=S^*/b_*\). In particular \(S/\sqrt{b_*}\) is unitary.
For a matrix \(B\) let \(J(B)\) be the \(\mathcal O\)-ideal
generated by its minors of size \(R_*=n_*-k_*\). An estimate using
the denominators of all \(R_*\) rows of the inverse would be too
large. Instead we have
\begin{equation}\label{eq:Jacobi}
 b_*^{k_*}J(M)\subseteq J(M'),\qquad
 b_*^{k_*}J(M')\subseteq J(M).
\end{equation}
Indeed a coefficient in the double Cauchy--Binet expansion of
a minor of \(M'\) is
\[
 \det((S^{-1})_{I,A_0})\det(S_{B_0,J})
 =\pm\det(S_{A_0^c,I^c})\det((S^{-1})_{J^c,B_0^c}).
\]
This is Jacobi's complementary-minor identity on the two
invertible change-of-basis matrices. The two full determinants
cancel. Only one complementary \(k_*\)-minor has denominators,
cleared by \(b_*^{k_*}\). The same argument in the reverse
direction proves both inclusions.

Write \(D_{\Z}=|\Tor\coker M|\). Smith form gives
\(J(M)=D_{\Z}\mathcal O\), since the integer B\'ezout combination
of the minors works also in \(\mathcal O\). A nonzero rank-size
minor of \(M'\) must select equal numbers of rows and columns in
each block, as seen from any nonzero determinant term. Each number
is at most the block rank, and their sum forces equality everywhere.
Thus the minor contains every nonsingular determinant. On the
singular blocks it is a product of the matching monomials.
In particular all these minors are divisible in \(\mathcal O\) by
\[
                       c=|\Delta_0|2^{P_{\min}}.
\]

Choose a minimizing matching in each singular block by the first
choice in a fixed ordering for its zero pattern. Raising all phases
to a common power prime to \(L_0\) preserves the pattern and the
choice. After removing the powers of two, the product \(W\) of
the selected nonzero factors \(1-\omega\) on these blocks is
therefore a nonzero rational algebraic integer. The complementary
product of all omitted nonzero factors, counting also every such
factor on the nonsingular blocks, is likewise a nonzero integer.
This is a product of individual site factors and uses no expansion
of a nonsingular determinant. At each site the two phase families
are uniform on their respective grids. The complete product in
modulus is \(r^{n_*/r}s^{n_*/s}\). Hence
\[
                1\le |W|\le r^{n_*/r}s^{n_*/s}.
\]
The selected minor has modulus \(c|W|\). The first inclusion
in \eqref{eq:Jacobi} gives \(b_*^{k_*}D_{\Z}/c\in\mathcal O\cap\Q
=\Z\). The second gives \(b_*^{k_*}c|W|/D_{\Z}\in\Z\), using
the selected minor up to sign. Consequently
\begin{equation}\label{eq:smith}
          c/b_*^{k_*}\le D_{\Z}\le b_*^{k_*}c|W|.
\end{equation}
By \eqref{eq:rank},
\(k_*\log b_*/n_*\le(1/r+1/s)\log(r^2s^2)=o(1)\)
in the specified regime. This proves the first line of
\eqref{eq:both}.

\subsection{Arbitrary minors and the cellular determinant}
The top nonzero exterior power has rank one, so its Hilbert--Schmidt
norm is the product of the positive singular values. This is the
Euclidean norm of all \(R_*\)-minors, the same for \(M'\) and \(M\).
Choosing matchings with the greatest possible number of \(P\)-edges
by zero pattern as above gives
\[
                    \fk M\ge|\Delta_0|2^{P_{\max}}.
\]
For an upper bound an arbitrary choice of a minor can depend on the
complex moduli. It need not be preserved by Galois automorphisms.

In a singular block label the \(L_0\) input columns of a maximum
matching by \(P,Q\), or unused. A \(P\) followed by \(Q\) would
use the same row twice. A \(Q\) followed by \(P\) leaves the
intermediate row unused, and different occurrences certify
different unused rows. There are \(k_\chi\) unused rows and
\(k_\chi\) unused columns. Transitions touching an unused column
number at most \(2k_\chi\). Thus there are at most \(3k_\chi\)
label changes in cyclic order.

For either phase family take
\[
 Z_h(\eta,\zeta)=
 \begin{cases}
  \log|1-\eta\zeta^h| & \eta\zeta^h\ne1,\\
  0 & \eta\zeta^h=1.
 \end{cases}
\]
For every fixed positive integer \(w\), averaging over the uniform
finite characters,
\begin{equation}\label{eq:window}
 \limsup_{i,j\to\infty}\E\left|\sum_{h=0}^{w-1}Z_h\right|
                 \le C\sqrt w
\end{equation}
with \(C\) independent of \(w\). Indeed the grids converge to
Haar measure on the two-torus and the fixed sum is almost everywhere
continuous there. Single-site second moments are uniformly bounded.
For grid size \(u\), the chord at distance \(j/u\le1/2\) from one
lies between \(4j/u\) and \(2\pi j/u\), and
\[
 \frac1u\sum_{j=1}^{\lfloor u/2\rfloor}
                   (1+\log(u/j))^2=O(1)
\]
by comparison with the corresponding integral. The fixed-window
sum has uniformly bounded second moment by Cauchy--Schwarz.
Truncation therefore gives convergence of the first absolute
moment. In the Haar limit the terms have mean zero and are pairwise
independent by the two-site computation in Section~\ref{sec:mixed}.
The square root of the variance gives \eqref{eq:window}.
The bound applies to any start by the permutation
\((\eta,\zeta)\mapsto(\eta\zeta^h,\zeta)\) of the grid.

Before choosing matchings partition each block into windows of
length \(w\) and a remainder. On a constant-label window the
selected log sum after removing powers of two is bounded above
by the sum of the absolute values of the two full window sums.
This also covers a window of unused columns. These upper bounds
are nonnegative and can be summed over \emph{all} characters
without conditioning on the occurrence of zeros or on the choice
of a matching. Dividing by \(n_*\) gives limsup \(O(w^{-1/2})\)
by \eqref{eq:window}. Nonconstant windows and remainders on the
singular blocks occupy at most \(3wk_*+wb_*\) sites. At each
the selected log is bounded above by \(\log 2\). Their proportion
vanishes for fixed \(w\) by \eqref{eq:rank}. Now let \(w\to\infty\).
The total selected log of these residual factors is bounded above
by \(o(n_*)\), uniformly over all minors.

The number of minors is at most
\(\binom{n_*}{k_*}^2=\exp(o(n_*))\), since
\(\log\binom nk\le k\log(\mathrm e n/k)\) for \(k>0\), with
zero log at \(k=0\). The Euclidean norm thus costs \(o(n_*)\)
on the log scale beyond the largest modulus. This proves the
second line of \eqref{eq:both}.

\subsection{Averaging the counts}
For \(0\le k<i\) the probability that \(d=3^{i-k}\) and a
\(P\)-zero occurs is \(d\varphi(d)/r^2=(2/3)3^{-2k}\). It is
\(3^{-2i}\) at \(k=i\) and zero beyond. Similarly the probability
for \(e=5^{j-l}\) and a \(Q\)-zero is \((4/5)5^{-2l}\) for
\(0\le l<j\), with endpoint \(5^{-2j}\). The product probabilities
have a summable majorant independent of \(i,j\), and
\(d/e=(r/s)5^l/3^k\). Lemma~\ref{lem:match} and dominated
convergence give
\[
      P_{\min}/n_*\to f(R),\qquad P_{\max}/n_*\to g(R),
\]
where the total corank correction tends to zero by
\eqref{eq:rank}. Equations \eqref{eq:baseline} and \eqref{eq:both}
prove \eqref{eq:two}, finishing Proposition~\ref{prop:mixed}.

\subsection{Reversing the phase families}
Use the same shift \(t\) and put
\[
             A^{\rev}=(1-y_3)-2(1-y_5)t .
\]
This reverses the two phase families. The infinite calculation and
corank bound are unchanged. The nonsingular contribution in units
of \(a\) is now \(1-5/6=1/6\). The total limiting probability of
zeros in both families is
\(B_*=\sum_{k,l} w_{kl}=(3/4)(5/6)=5/8\). Replacing \(X\) by
\(1/X\) in the two counts uses
\((1-X)_+=1-\min(1,X)\) and \(\min(1,1/X)=1-(1-1/X)_+\).
The limiting coefficients at the same ratio \(R\) are therefore
\begin{equation}\label{eq:reverse}
 \begin{array}{c|cc}
     &\lim\alpha/a&\lim\beta/a\\ \hline
 A&1/4+f(R)&1/4+g(R)\\
 A^{\rev}&1/6+B_*-g(R)&1/6+B_*-f(R).
 \end{array}
\end{equation}

\section{Prescribing both coordinates}\label{sec:prescribe}

\subsection{One fixed group}
Take \(\Gamma=(\Gamma_3\times\Gamma_5)^3\), with the product of
the finite classifying spaces of Proposition~\ref{prop:lock}.
Index the three pairs by \(j=1,2,3\). In each pair use \(A_j\)
of \eqref{eq:mixed} and its reversal \(A_j^{\rev}\)
of Section~\ref{sec:minors}. In the first pair also use
\(D_p=1-2(1-y_p)x_p\) on its \(p\)-factor. Write \([2]\) for the
scalar multiplier by two. The formal list for the
construction of Section~\ref{sec:realization} is
\begin{equation}\label{eq:list}
 \mathcal T=2(A_1-A_1^{\rev})+D_3-D_5+[2]
              +(A_2+A_2^{\rev})-(A_3+A_3^{\rev}).
\end{equation}
Each positive term is a separate block in degree \(d_\nu=3\)
and each negative term a separate block in degree \(d_\nu=4\).
The coefficient two on a parenthesis denotes two copies. Thus
the signs in the torsions are the negatives of the formal signs.
Every infinite log determinant is \(a\) and the formal coefficients
sum to one. This defines \(G_K,Z_K\), independent of any target set.
They have the asserted finiteness properties, and
\(\rho^{(2)}(G_K)=-a\) with zero \Lsq{}-Betti numbers by
Proposition~\ref{prop:up}.

In any finite quotient of \(\Gamma\) each Heisenberg restriction
is principal by \eqref{eq:restriction}. Within a pair the two
images commute and have coprime orders \(r^3,s^3\), so generate
their direct product. Different pairs at the same prime may have
overlapping images. Since each block is supported on a single
pair, repetition over left cosets gives the required normalized
values in all cases.

Write
\[
       S(R)=f(R)+g(R),\qquad H_0(R)=g(R)-f(R).
\]
At limiting ratios \(R_j\) of the two levels of each pair, the
first pair together with the scalar contributes in both coordinates,
in units of \(-a\), the coefficient
\[
 2(S(R_1)+1/4-1/6-5/8)+1/4-1/6+1=2S(R_1)
\]
by \eqref{eq:principal} and \eqref{eq:reverse}. The two formal
coefficients for \(A+A^{\rev}\) are
\(25/24-H_0(R),25/24+H_0(R)\).
Consequently the vector of main terms in \eqref{eq:transfer},
divided by \(-a\), tends to
\begin{equation}\label{eq:coordinates}
 \big(2S(R_1)-H_0(R_2)+H_0(R_3),\
      2S(R_1)+H_0(R_2)-H_0(R_3)\big).
\end{equation}

\subsection{Choice of ratios}
The series \eqref{eq:series} converge uniformly by summability of
the weights. The continuous function \(S\) extends at \(0,\infty\)
with values \(0,2B_*=5/4\). The function \(H_0\) is the weighted
sum of \(\min(X_{kl},1/X_{kl})\). It tends to zero at both ends,
and at \(R=1\) the term \(k=l=0\) alone gives
\(H_0(1)\ge8/15>1/2\). Hence for \(u,v\in[0,1]\) we can arrange
\[
        2S(R_1)=(u+v)/2,\qquad
        H_0(R_2)-H_0(R_3)=(v-u)/2
\]
to arbitrary accuracy using positive finite ratios. For example
to obtain \((0,1)\) take both right sides equal to \(1/2\).
For \((1,0)\) interchange the second and third pairs. Values at
the ends are approached by continuity.

For any fixed \(R>0\) there are \(i,j\to\infty\) with
\(3^i/5^j\to R\). Indeed \(\log3/\log5\) is irrational and every
tail of its rotation is dense modulo one. Choose \(i\) arbitrarily
large so that \(i\log3/\log5-\log R/\log5\) approaches an integer
\(j\), necessarily tending to infinity. This permits arbitrary
lower thresholds on both exponents.

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Concatenate finite \(1/k\)-nets in \(E\), for \(k=1,2,\ldots\),
to obtain targets \((x_i,y_i)\) with cluster set precisely \(E\).
Every point of \(E\) is approached once per net and all targets
belong to the closed set \(E\). At step \(i\) impose the finite
constraint \(M\) of Section~\ref{sec:constraint}, including \(M_0\),
the preceding kernel and the next enumerated normal subgroup.
Take \(B_0\) and then \(m\) there, so large that the terms involving
\(\log(2m)/m\) in the two statistics cost less than \(1/(4i)\)
in maximum norm.

Choose three positive finite ratios as above for
\((u,v)=(-x_i/a,-y_i/a)\) so that \(-a\) times
\eqref{eq:coordinates} is within \(1/(4i)\) of the target.
For these \emph{fixed} ratios choose levels on the six factors
along the approximating sequences. Require them strictly higher
than their current restrictions from \(M\). By the finite formulas
choose them large enough that the main terms are within \(1/(4i)\)
of their limiting vector and that the remaining error involving
\(\epsilon\log(2bm)\) is below \(1/(4i)\). This is possible by
\eqref{eq:rank}, since \(b,m\) have already been fixed. We use
no uniform rate as one of the requested ratios tends to zero
or infinity.

Intersect \(M\cap\Gamma\) with the six pulled-back kernels of
Proposition~\ref{prop:lock} at those levels to obtain \(U\).
On each given Heisenberg subgroup all other new kernels contain
the whole subgroup. The previous restriction is principal and
the new one is deeper, so the exact requested level is retained.
The kernel in \eqref{eq:product} descends strictly and lies in
\(M\). This constructs a profinitely cofinal normal residual
chain. Its two statistics are within \(1/i\) of their target at
each step, so their joint cluster set is precisely \(E\).
\end{proof}

Projection gives arbitrary nonempty closed sets in \([-a,0]\)
for either coordinate. There are smaller realizations for two
special questions. The first pair with
\(2(A_1-A_1^{\rev})+D_3-D_5+[2]\) alone realizes any closed
nonempty subset of the diagonal segment, by the range of \(2S\).
For integral torsion alone one can use \(4A_1-6D_3+3D_5\).
The formal sum of coefficients is one, and the integral coefficient
is \(4(1/4+f)-6/4+3/6=4f\). Its continuous range in the endpoint
closure runs from zero to \(5/2\). This last construction requires
only \eqref{eq:smith} and the nonsingular calculation of
Section~\ref{sec:mixed}, independently of the bound
\eqref{eq:window}.

\section{Integral representations and their limitations}
\label{sec:reflection}

\subsection{A finite-rank form for the lifted graph}
We prove the embedding in Theorem~\ref{thm:linear}. For finite
graphs the connection between right-angled Artin and Coxeter groups
is due to Davis--Januszkiewicz \cite[theorem and corollary]{DJ}.
For the infinite-dihedral graph product argument see
Januszkiewicz--\'Swi\k{a}tkowski \cite[before Corollary~5.4]{JS}.
Here the lifted graph can be infinite. We construct a finite-rank
integral form preserved by the prescribed deck action.

Let \(\Gamma=H^k\) and use the integral coordinates \(x^a y^b z^c\)
on each factor. Multiplication adds the correction \(-ba'\)
and inversion sends \((a,b,c)\) to \((-a,-b,-c-ab)\). Thus both
operations are integral polynomials. Double each vertex of the
graph of \(X\) into nonadjacent letters \(v^+,v^-\) and put all
four edges over every old edge. The deck action preserves signs.
Use the free action on vertices to index the doubled letters by
\((h,c)\), with \(h\in\Gamma\) and \(c\) in a finite set of
orbit representatives called colours. There are no edges within
one colour since the ends of an edge project to distinct vertices.
For distinct colours let
\[
       E_{cd}=\{g\in\Gamma:(1,c)\text{ is adjacent to }(g,d)\}.
\]
These sets are finite by local finiteness. Define
\[
       \lambda(g)=\|\operatorname{coord}(g)\|^2+
                         \|\operatorname{coord}(g^{-1})\|^2 .
\]
It is invariant under inversion and zero precisely at the identity.

On the direct sum freely generated over \(\Z\) by \(e_i\) for
doubled letters \(i\) and an extra \(e_*\), form a symmetric
pairing \(B\). Order the colours. For \(i=(h,c), j=(k',d)\)
and \(g=h^{-1}k'\) set
\begin{equation}\label{eq:form}
 B_{ij}=\begin{cases}
     1-2\lambda(g)&c=d,\\
     -\displaystyle\prod_{v\in E_{cd}}\lambda(v^{-1}g)&c<d .
          \end{cases}
\end{equation}
Use symmetry for \(c>d\), the empty product one, and
\(B_{**}=1,\ B_{*i}=-1\). This integral form is deck invariant
with the star fixed. It equals one on the diagonal, vanishes on
adjacent pairs and is at most \(-1\) on distinct nonadjacent pairs.

For each colour pair the entries of \eqref{eq:form} are polynomials
of bounded degree in the two coordinate tuples. Thus the rational
row space lies in the span of finitely many monomials in the
column coordinates times column-colour indicators, together with
the extra coordinate and the star row. This proves finite rank of
the entire matrix. Pairing with a finite set of actual rows spanning
that space gives a map to \(\Z^n\) whose kernel is exactly the
integral radical. The quotient is therefore finite free. Reflections
\[
             s_i(w)=w-2B(w,e_i)e_i
\]
are integral involutions fixing the radical, and adjacent
reflections commute. Deck permutations preserve the radical and
conjugate the reflections according to their indices. This gives
the semidirect representation on the quotient by sending
\(g_v\mapsto s_{v^+}s_{v^-}\).

\subsection{Faithfulness through the quotient}
Take a nonidentity Artin word and combine syllables in nonzero
powers by commuting and cancelling whenever possible. A nonempty
word remains. Between consecutive syllables at the same vertex
there is a distinct noncommuting vertex, since otherwise they
could be combined. In the expanded reflection word every pair of
successive occurrences of the same letter has an intervening
distinct noncommuting letter. Inside one power the opposite sign
provides it. Across powers the separating vertex does. This
property is unchanged on reading the word in action order, also
for negative powers.

Work first on the free module. Starting at \(e_*\), application
of \(s_i\) changes only \(c_i\) in \(e_*+\sum c_j e_j\), by
\begin{equation}\label{eq:update}
           c_i\longmapsto -c_i+2+
                    2\sum_{j\ne i}(-B_{ij})c_j .
\end{equation}
Every update strictly increases its coefficient and leaves it
greater than the current coefficient at each distinct noncommuting
letter. For a first occurrence this follows from \eqref{eq:update} with \(c_i=0\)
and nonnegativity of all previous coefficients. At a repeat, a
noncommuting letter has been updated since the last occurrence,
so by induction its coefficient exceeds the unchanged \(c_i\).
If \(D_0\) is the largest such coefficient, the new value is at
least \(2+2D_0-c_i>D_0\). This proves the induction. Pairing
the displacement with \(e_*\) gives \(-\sum c_i<0\), so the word
survives modulo the radical. Finally take the direct sum with
the representation through the deck projection given by the
\(k\) standard unitriangular blocks of \(H\). It detects every
nontrivial deck component. This proves the embedding, including
the assertion of Theorem~\ref{thm:main} about \(G_1\).

\subsection{Prescribing the square in a linear group}
Use \(H^6\) in place of the six factors in
Section~\ref{sec:prescribe}, taking separate principal \(3\)- or
\(5\)-power levels on the corresponding copies. Use the same list
\eqref{eq:list}. Products of these levels separate the deck group
by the normal coordinates. To arrange residuality on the fibre,
enumerate its nonidentity words. At each step take auxiliary levels
sufficiently deep to retain the induced support of the next word
as in Lemma~\ref{lem:resid}, and at least as deep as the previous
levels. Choose a finite equivariant fibre quotient separating it,
and take the simultaneous image with the entire old fibre quotient,
including its cyclic coordinate. Its action factors through the
auxiliary deck quotient. Choose the new prime \(m\) after this
image, then increase the six exponents for the ratio estimates
and \eqref{eq:transfer}.

The new kernel lies inside the previous one on both components.
It excludes the chosen word and descends strictly on the deck
group. Thus we obtain a normal residual chain. The proof of
\eqref{eq:coordinates} and the net construction are unchanged,
so the two statistics on the new fixed classifying space have
the prescribed cluster set. The deck-axis quotient of order two
is missed at every stage.

\subsection{Why the other acting groups are nonlinear}\label{sec:nonlin}
We give the specialization argument explicitly, see also Nica
\cite[Theorem~3.1 and Lemma~3.2]{Nica}. Suppose a finitely generated
linear group over a field has an element \(z\) of infinite order
whose order in every finite image is a power of a fixed prime
\(p\). Let \(R\) be the domain generated over the prime ring by
the entries of generating matrices and their inverses. This ring
is Noetherian. All its maximal residue fields are finite. In
positive residue characteristic this is Zariski's lemma. A residue
field of characteristic zero would be a number field by the same
lemma over \(\Q\), but its finitely many ring generators would be
integral outside finitely many primes and could not generate all
rational denominators. The maximal ideals intersect in zero, since
localizing at a nonzero element and taking a maximal ideal gives
a finite-field specialization avoiding that element.

In characteristic different from \(p\) choose a maximal ideal
\(\mathfrak m\) avoiding \(p\), of residue characteristic \(q\ne p\).
All \(R/\mathfrak m^j\) are finite because the successive ideal
quotients are finite-dimensional over the residue field. The
successive congruence kernels on general linear groups embed by
matrix differences into the additive matrices on these quotients,
so are \(q\)-groups. The successive orders of \(z\) must therefore
be constant, being powers of \(p\). Krull intersection in
\(R_{\mathfrak m}\) and injectivity of the localization imply that
the first residue order kills \(z\) over \(R\). In characteristic
\(p\) all residue images are unipotent. Thus
\((z-I)^n=0\) for the matrix size \(n\) by zero intersection of
maximal ideals. A sufficiently large \(p\)-power again kills \(z\).

This contradiction and \eqref{eq:restriction} exclude linearity
of every \(\Gamma_p\) and of the two groups containing such
factors. In characteristic zero the same congruence argument
shows that at any available residue characteristic \(q\), the
\(q\)-parts of the orders of an infinite-order element are
unbounded. Otherwise its orders along these reductions would
divide a fixed multiple of the first order. All but finitely many
primes are available, since a maximal ideal after rationalizing
gives a specialization into a number field and one can reduce
outside the finitely many denominators. For integral matrices
every prime is available.

An embedded \(H\) is itself impossible in positive characteristic.
Over the algebraic closure each generalized eigenspace of the
central matrix is invariant under \(x,y\). Taking the determinant
of their commutator on that space shows that the eigenvalue
raised to its dimension is one. Some power of the central matrix
is unipotent and hence has finite order. It follows that in any
finitely generated linear group containing \(H\), a profinitely
cofinal chain acquires all but finitely many primes in the central
orders. By Section~\ref{sec:primes} this rules out the particular
determinant defect of \(D\) along such chains. It does not prove
a general torsion convergence statement.

\subsection{Geometric restrictions}
Each of the example groups contains \(H\). In a proper cocompact isometric
action on a proper \(\mathrm{CAT}(0)\) space each element is
semisimple. Indeed translate a minimizing sequence to a compact
set and pass to a constant conjugate by properness. An infinite-order
element therefore has positive translation length, growing linearly
on powers by the axis theorem \cite[Theorem~II.6.8(1)]{BH}. But
\([x^m,y^m]=z^{m^2}\) has displacement at any chosen basepoint bounded
by \(2m\) times the sum of the displacements of \(x,y\). This is
impossible. Common powers of \(x,y\) give the same contradiction
in a finite-index subgroup. A compact special group acts
geometrically on the universal cover of its nonpositively curved
cube complex, so this excludes virtually compact special hosts.
The subgroup \(\langle y,z\rangle\cong\Z^2\) excludes hyperbolic
hosts \cite[Corollary~III.\(\Gamma\).3.10(2)]{BH}. This completes
Theorem~\ref{thm:linear}.

\section{Closed smooth manifolds and analytic torsion}
\label{sec:smooth}

We use the odd-dimensional thickening theorem of He--Jian
\cite[Theorem~4.1, \S5.1 and Proposition~6.2]{HJ} for the
identity deck quotient. We give the details of the specialization
to vanishing normalized Betti numbers, including the homology
metric comparison. In this situation the additive constant in the
normalized comparison vanishes.

\subsection{The boundary complex}
Let \(Z=Z_K\) or \(Z_U\), write \(G=\pi_1Z,\ r_0=\dim Z\) and
take an odd integer \(d\) such that
\(k=d+1\ge\max(6,2r_0+2)\). A smooth oriented \(k\)-thickening
of \(Z\) exists by Bokor et al.\
\cite[definition of thickening and Theorem~4.1(1)]{Bokor}.
Thus we have a compact oriented smooth \(W\simeq Z\) such that
\(M=\partial W\to W\) induces an isomorphism of fundamental
groups. Since \(H^k(W;\Z)=H^{k-1}(W;\Z)=0\), relative duality
gives \(H_0(W,M;\Z)=H_1(W,M;\Z)=0\). It follows that \(M\)
is connected. In particular the full fundamental group of \(M\)
is \(G\).

Put \(C=C_*(\widetilde Z)\) and use the group involution in the
dual. Equivariant Poincar\'e--Lefschetz duality gives the relative
chains of \((\widetilde W,\widetilde M)\) up to integral chain
homotopy as \(C^{k-*}\). Concretely, dual handles relative to
the boundary have transposed incidence matrices with inverse
deck labels, up to orientation signs. Transport along the lifted
equivalence with \(Z\) then gives the asserted complex. In these
models the absolute-to-relative chain map \(C\to C^{k-*}\)
is zero by degree, since \(k-r_0>r_0\). The cellular pair
sequence splits in each degree, so the desuspended cone of this
map models the boundary chains. Indeed projecting the cone of
the original quotient map onto the cone of the identity of the
quotient leaves the suspended kernel, and replacing the two ends
by chain equivalent complexes preserves the cone up to chain
homotopy. We have proved the integral equivalence
\begin{equation}\label{eq:dual}
           C_*(\widetilde M)\simeq C\oplus C^{d-*}.
\end{equation}

At every finite level inverse deck labels become transposed
permutations. The second summand descends to the ordinary dual
of the finite chains, in reversed degrees. By the universal
coefficient theorem its torsion in degree \(j\) comes from
\(\operatorname{Ext}^1_\Z(H_{d-j-1}(Z_N;\Z),\Z)\). Its order
agrees with the order of torsion in that homology group and the
signs agree since \(d-1\) is even. Thus at every level
\begin{equation}\label{eq:double}
 \rho^\Z(M_N)=2\rho^\Z(Z_N),\qquad
 \sum_j b_j(M_N)=2\sum_j b_j(Z_N).
\end{equation}
For cellular torsion, a differential with source degree \(j\)
and its transpose with source degree \(d+1-j\) have the same
positive singular values and signs. On completion the same
holds for the nonzero singular laws by traciality. The dual has
zero reduced homology since the original does. The fixed integral
equivalence costs zero upstairs by Section~\ref{sec:infinite},
giving determinant class and \(\rho^{(2)}(\widetilde M)=-2a\).
Downstairs \eqref{eq:reg} bounds its cost by \(O(\sum_j b_j(Z_N))\).
For any normal residual chain the latter is \(o(I_N)\) by
L\"uck's approximation theorem \cite[Theorem~0.1]{LuckApprox},
applied to the finite base \(Z\) and the empty subcomplex.

\subsection{Uniform control of the cohomology metrics}
Fix any Riemannian metric and a smooth triangulation on \(M\)
and lift both to the covers. Use Ray--Singer analytic torsion
\(T_{\an}\) with the convention of Burghelea--Friedlander--Kappeler--McDonald
\cite[footnote~1, Proposition~1 and Theorems~1--2]{BFKM}.
Their comparison, including the smooth triangulation case,
gives analytic determinant class and equality of the infinite
analytic and cellular torsions here, since the reduced homology
vanishes. The combinatorial sign agrees with \eqref{eq:TS}.
In \(\frac12\sum_j(-1)^{j+1}j\log\fk\Delta_j\), the two
Laplacian occurrences of \(d_j\) together give
\((-1)^{j+1}\log\fk d_j\).

At finite levels use the same comparison with trivial real
coefficients. The difference between \(\log T_{\an}(M_N)\)
and the cellular torsion in lifted simplex bases is an alternating
metric term on cohomology. Its absolute value is bounded by the
sum of the absolute log determinants of harmonic integration on
cohomology with its two metrics. We show that this is
\(O(\sum_j b_j(M_N))\) with a constant independent of the cover.

For integration from harmonic forms to simplicial cochains, cover
each closed simplex by finitely many smaller coordinate neighborhoods
compactly contained in larger evenly covered ones. Interior elliptic
estimates for the fixed metric bound the supremum on the smaller
neighborhood by a constant times the local \Lsq{}-norm on the
larger. The simplex volumes are fixed. The lifted larger neighborhoods
with these incidences have uniformly bounded overlap, so summing the
squared bounds controls the integration norm. Orthogonal projection
to harmonic cochains is contractive.

For the inverse take a smooth partition of unity subordinate to
open vertex stars and lift it to their separate sheets. Write
\(\phi_v\) for the lifted functions. Send the cochain of an
oriented simplex \([v_0,\ldots,v_j]\) to
\[
 j!\sum_{i=0}^j(-1)^i\phi_{v_i}\,
 \mathrm d\phi_{v_0}\wedge\cdots\wedge
 \widehat{\mathrm d\phi_{v_i}}\wedge\cdots\wedge
 \mathrm d\phi_{v_j}.
\]
This smooth Whitney map is uniformly bounded from cochains to
square-integrable forms, by the fixed functions and derivatives
and bounded overlap. Intersecting star supports correspond to
vertices of a simplex. The identities \(\sum_v\phi_v=1\) and
\(\sum_v\mathrm d\phi_v=0\) show that the map commutes with
coboundary. Indeed the derivative above is
\((j+1)!\,\mathrm d\phi_{v_0}\wedge\cdots\wedge\mathrm d\phi_{v_j}\),
which is also the alternating sum from inserting one vertex.

On a different \(j\)-simplex some missing vertex has both function
and restricted differential zero. On the given simplex the
partition map into the standard simplex preserves every face.
Its straight-line homotopy to the barycentric map has relative
degree one, so the pullback of the normalized Whitney volume
integrates to one. In degree zero this is evaluation at the vertex.
Thus integration composed with this map is the identity. On
cocycles, harmonic projection of the resulting closed form
preserves its de Rham class and has norm at most one. By the
de Rham isomorphism we obtain a uniformly bounded inverse on
harmonic spaces. This proves the claimed log determinant bound.

\begin{proof}[Proof of Corollary~\ref{cor:man}]
Combining \eqref{eq:dual}, \eqref{eq:double} and the two metric
estimates gives, along every normal residual chain,
\[
 \left(\frac{\rho^\Z(M_N)}{I_N},\frac{\log T_{\an}(M_N)}{I_N}\right)
              =2\big(T(N),C_Z(N)\big)+o(1).
\]
The first coordinate is exact. The chains of
Theorem~\ref{thm:square} therefore realize \(2E\) for every
fixed lifted metric. Theorem~\ref{thm:uniform} gives the doubled
all-chain integral bound. Finally \(H_d(M;\Z)=\Z\) whereas
\(H_d(Z;\Z)=0\), since \(d>r_0\). If \(M\) were aspherical,
the two classifying spaces of \(G\) would be homotopy equivalent,
a contradiction.
\end{proof}

\section{Comparison with other constructions}\label{sec:related}

\subsection{Determinants and finite complexes}
In Kammeyer \cite[Theorems~2 and~8]{Kam} the single-block
nonaspherical input \(Y\) of Section~\ref{sec:input}
has limsup of normalized signed integral torsion at most
\((\log 5)/3<\log 2\) on the principal \(3\)-power chain.
His Theorem~6 gives cellular failure on a different complex.
His Theorems~14 and~30 give failure of determinant approximation
on every residual chain, with a bound on every finite quotient
of a two-generated group in Theorem~30. Theorem~\ref{thm:uniform}
concerns the signed order in actual subgroup homology.

For powers \(p^i\) of a fixed odd prime \(p\), Boschheidgen
\cite[Theorems~1.2 and 4.2]{Bos} computed the limiting algebraic
zero-eigenvalue mass \(p/(p+1)\) of the unshifted difference \(a-b\).
For Kammeyer's shifted element, Ferudun
\cite[Theorems~1--2]{Fer} obtained the exact log limit
\((\log 2)/(p+1)\) and the corresponding signed homology limit on
one nonaspherical finite three-complex. Guo et al.\
\cite[Appendix~J.5]{Epoch} discuss general multipliers and distinguish
finite calculations from the estimates for the limit.
He--Jian \cite[Theorem~1.4(i)]{HJdet} treat odd principal quotients.
The draft of the Jason Gray mathematics programme
\cite[Theorem~3.1 and p.~4]{Gray} gives a finite-quotient defect
formula and a nonconvergent residual tower.

For the Heisenberg element, \cite[Theorem~D and \S6]{SChen}
distinguishes convergence over all finite quotients ordered by
refinement from the oscillation along \eqref{eq:quotients}.
The arbitrary closed cluster sets in Theorem~A of that work use
Baumslag's metabelian group. Its Corollary~C concerns fourth
homology on a closed PL \(12\)-manifold. The rectangular method in
\cite[\S5.1]{SChen} gives an infinite determinant and the finite
estimate there includes an error for simultaneous zeros. In
\eqref{eq:reverse} both kinds of zeros occur together with limiting
probability \(5/8\). The two contributions of this event are
computed separately in \eqref{eq:both}.

For prescribed joint cluster sets of normalized log
pseudodeterminants of a family of matrices along one cofinal normal
chain refining a prescribed quotient in finitely generated residually
finite large groups, see requirebuzz
\cite[Theorem~1]{RequirebuzzJoint}. By contrast,
Theorem~\ref{thm:square} separates the Smith torsion order from the
positive singular product on the \emph{same} finite covers, with
both realized as torsions of a single finite classifying space.

\subsection{Constraints on the acting group}
There is a dimension obstruction to using the metabelian example
of \cite{SChen} as a subgroup. The additive part of Baumslag's
finitely presented group contains independent translates
\(1,X,\ldots,X^{k-1}\) for every \(k\), already in its
\(\Z\wr\Z\) subgroup \cite{KR}. Every finite-index subgroup meets
each such \(\Z^k\) in a lattice of rank \(k\). Restricting a free
finite-dimensional contractible complex to that lattice contradicts
\(H^k(\Z^k;\Z)\ne0\) for large \(k\). Thus even its virtual
cohomological dimension is infinite. Pullback through a proper
epimorphism retains the kernel. Also an infinite residually finite
solvable group of type \(F\) has zero normalized homology torsion
growth by L\"uck \cite[Theorem~1.14]{LuckGrowth}. This still
allows solvable acting groups in the construction.

For comparison, in \(BS(1,m)=\Z[1/m]\rtimes\Z\), \(|m|>1\),
the base has cyclic image in any finite quotient, since the
ascending union of cyclic images stabilizes. Its order \(u\)
is prime to \(m\). Multiplication by \(m\) permutes its characters,
so only the trivial character can visit the trivial phase, with
mass \(1/u\to0\) on residual chains. This only excludes a positive
fraction of exact zeros from this source. For the elementary
Heisenberg subgroup in \(\SLthree(\Z[1/m])\), reduction modulo
any prime \(q\nmid m\) gives order \(q\) for the standard central generator,
so Section~\ref{sec:primes} applies on cofinal chains.

Two further classes illustrate the prime condition. In a polycyclic
group every infinite-order \(z\) has order divisible by any prescribed
prime \(q\) in some finite image. Induct on a cyclic subnormal series.
If the projection to the top cyclic quotient has infinite order,
reduce modulo \(q\) times the absolute value of that projection.
Otherwise a positive power of \(z\) lies in the preceding normal
term and still has infinite order. Apply induction there and shrink
the resulting finite-index kernel to a characteristic subgroup
by intersecting subgroups of the same index, using finite generation.
The resulting finite-by-cyclic quotient of the host is virtually
cyclic, hence residually finite. A finite intersection retains its
finite normal subgroup injectively in a further finite quotient.
The order of \(z\) is a multiple of the order of the chosen power.

For a finitely generated torsion-free metabelian host with derived
group \(A_0\) of finite rank \(d\), the conjugates of finitely
many commutators of generators generate \(A_0\) additively.
Clear denominators in a rational basis for those commutators and
for the conjugation matrices of the generators and their inverses.
Then \(A_0\subseteq\Z[1/m]^d\) for some \(m\). A nonidentity
Heisenberg center \(z=[x,y]\) has a coordinate surviving reduction
for all but finitely many primes \(q\), hence \(z\notin qA_0\).
The group \(A_0/qA_0\) is finite. Independence modulo \(q\)
implies integral independence on lifting, since one can divide
a nonzero relation by the common \(q\)-power by torsion-freeness.

Modulo \(qA_0\) the host has finite derived subgroup. Its centralizer
of that subgroup has finite index, is finitely generated and has
class at most two. Powers given by the derived exponent are central
in the centralizer, whose quotient by its center is therefore
finitely generated abelian of finite exponent. The host quotient
is virtually abelian, hence residually finite, so some finite image
retains \(z\) of order \(q\). This argument covers metabelian
hosts of type \(F\), since cohomological dimension bounds abelian
rank and ensures torsion-freeness. In these cases cofinality forces
the actual acquisition of the indicated primes.

\subsection{Artin groups and finiteness}
The semidirect product in Proposition~\ref{prop:aspherical} is
a graph-wreath product in the sense of Kropholler--Martino
\cite[Theorem~A and \S\S2.1, 3.1]{KM}. In their finiteness criterion
the simplex modules here are finite free over \(\Z\Gamma\), since there
are finitely many simplex orbits and stabilizers are trivial by the
barycenter test. This gives type \(F_n\) for each \(n\).
The signed link and the coordinate-sum map occur in Bestvina--Brady
\cite[Definition~5.7 and Theorem~5.12]{BB}. The lifted Artin action
and its vertex stabilizer appear explicitly in Leary
\cite[proof of Corollary~10.5]{Leary} and Leary--Vankov
\cite[\S2]{LV}. Leary's earlier result \cite[Theorem~7]{LearyOld}
treats the extension of the height kernel under contractibility
or acyclicity hypotheses on the input.

In the action of \(A_X\rtimes\Gamma\) on the universal cover of \(S_X\),
a vertex stabilizer is conjugate to \(\Gamma\), and positive-dimensional
cube stabilizers are trivial. Indeed a stabilized cube projects to
a torus cell indexed by a stabilized nonempty simplex of \(X\).
This forces the deck coordinate to be trivial, and an Artin deck
transformation preserving a cube fixes its center. There are finitely
many cube orbits. Thus a finite classifying space also follows by
replacing the vertex orbit with a free model for its stabilizer, as
in \cite[(3.5) and Theorem~3.6(iv)]{HL}. The trivial stabilizers
have \(b_0^{(2)}=1\), so the hypothesis of Theorem~3.7 there fails.

Nor does this action have a strict fundamental domain as in
Okun--Schreve \cite[Theorems~1.1 and 5.4, Corollary~6.3]{OS}.
Its orbit space is \(S_X/\Gamma=S_L\), by lifting the simplices of
\(L\). A strict fundamental domain would give a section of the
orbit map from a contractible space, whereas \(S_L\) retracts onto
a coordinate circle. The vanishing argument in the remark on
p.~16 of \cite{OS} requires the stabilizer hypothesis at every
cell. In \eqref{eq:pushout} the section has image \(\Gamma\) on
fundamental groups, and its varying covers \(F_{U_i}\) are essential.

For residual finiteness of graph-wreath products see Needham
\cite[Theorem~1.1]{Needham}. Vankov \cite[Theorem~1.3]{Vankov}
treats generalized Bestvina--Brady quotients, and the obstruction
of Fournier-Facio et al.\ \cite[Theorem~1.5]{FF} assumes an
infinite-dimensional flag complex.

Closest to the geometric setup here is Requirebuzz
\cite[Theorem~3, Lemmas~5--6, \S4.3, Proposition~9 and \S7, p.~11]{RequirebuzzNS},
who constructs finite classifying spaces for graph-wreath products
to realize zero and transcendental Novikov--Shubin invariants.
That general framework accommodates cyclic vertex groups, yields a
mapping-cone resolution with an explicit cyclic diagonal cone
comparison in \S7, p.~11, and in its spectral application employs an
operator equivalent to Kammeyer's (\(2x-2-y\) becomes
\(1-2a+2b\) after left multiplication by \(-y^{-1}\) with
\(a=y^{-1}x\) and \(b=y^{-1}\)). Spectral-density comparison near
zero up to dilation determines neither the full logarithmic
Fuglede--Kadison determinant nor the integral torsion of finite
covers. Our use of the finite model in Section~\ref{sec:realization}
is to exhibit a marked pair controlling both \Lsq{}-torsion and
finite-cover integral homology.

Closely related on the homological side is D'Ambrosio
\cite{DAmbrosio}, who constructs for each integer \(m\ge2\) a fixed
compact special group with a finite classifying space,
det-\Lsq{}-acyclic with \(\rho^{(2)}\ge\log m\), realizing every
nonempty closed subset of \([0,\log m]\) as the cluster set of
normalized degree-two integral torsion along cofinal normal chains,
with normalized log torsion tending to zero in all other degrees
\cite[Theorem~1.2 and Corollary~1.3]{DAmbrosio}. Taking the singleton
zero gives a group counterexample, and \cite[Lemma~3.1]{DAmbrosio}
embeds the group in a finite-graph Artin group and hence in an
integral linear group.
His finite comparison \cite[Proposition~4.1]{DAmbrosio} closely
overlaps Sections~\ref{sec:infinite}--\ref{sec:finite}: it refines
a prescribed finite quotient while retaining the free-group image,
splits coefficients into constants and augmentation on a central
cyclic subgroup, and uses the clique product with integral error
\(O((1+\log s)/s)\); see also
\cite[Proposition~5.2 and Remark~5.3]{DAmbrosio} for infinite
torsion and nonsingular finite inputs. Theorem~1.2 of
\cite{DAmbrosio} does not assert the all-chain uniform gap of
Theorem~\ref{thm:uniform}, the integral and cellular prescription of
Theorem~\ref{thm:square}, its integral and analytic counterpart in
Corollary~\ref{cor:man}, or the pro-\(3\) Heisenberg construction
of Theorem~\ref{thm:main}. Nor does a fully cofinal linear
homological example invalidate the final conclusion of
Section~\ref{sec:nonlin} for the multiplier \(D\) on a Heisenberg
subgroup.

\subsection{Field coefficients and the integral index}
The cubical boundary with factors \(v-1\) appears in
Papadima--Suciu \cite[(14)]{PS}. For field homology of right-angled
Artin groups see Avramidi--Okun--Schreve \cite[Theorem~1]{AOS},
and for Artin kernels see Fisher--Hughes--Leary
\cite[Theorem~C and Conjecture~3.14]{FHL}. L\^e
\cite[Theorem~4]{Le} relates cyclic torsion growth for finite free
Laurent chain complexes to Mahler measure. In
Proposition~\ref{prop:small} the action on integral homology gives
a direct logarithmic bound at each fixed stage.

More specifically, Yifeng Li \cite[Theorem~1.1]{YLi} constructs
for each prime \(p\) a five-dimensional compact special example
with two residual chains of \(p\)-power index giving distinct
mod-\(p\) Betti limits in degrees three and four. His general
construction uses the subdivision graph of a simplicial complex
on which a finite-rank free group acts freely on vertices, with
finitely many vertex orbits and finitely many incident faces per
vertex. Proposition~10.1 of \cite{YLi} lifts the prescribed chains
with the exact intersections. The comparison uses the product of
shift differences over a clique, with identity for the empty clique
\cite[Proposition~11.3(ii)]{YLi}.

In Li's setting take a finite-index subgroup \(\Gamma'\) of the
free acting group and a normal finite-index kernel \(\Lambda\)
in the resulting semidirect product. Suppose every Artin generator
has order at least an integer \(N\ge1\) in the quotient. Li
\cite[Proposition~11.8, Lemma~11.9, Propositions~11.10--11.11 and
Theorem~12.1(i)]{YLi} compares the normalized field Betti number of
\(\Lambda\) in degree \(q\ge3\) with the simplicial quantity in degree
\(q-1\) divided by \([\Gamma':\Gamma'\cap\Lambda]\). The absolute
error is at most
\[
       \frac{q a_q+\max\{(q-1)a_{q-1},(q+1)a_{q+1}\}}{N},
\]
where \(a_j\) counts the Salvetti \(j\)-cube orbits of the semidirect
product. See \cite[Theorems~1.2 and 13.4]{YLi} for the transfer and
realization of field nullities and \cite{YLiRanks} for
positive-characteristic ranks in Kazhdan groups. The embedding in
\cite[Theorem~1.1]{YLiRanks} concerns prescribed residual
\(p\)-chains. Equation~\eqref{eq:restriction} concerns every
finite image. Such rank estimates
leave open the integral index \(J\) in \eqref{eq:index}.

\subsection{Manifolds and the choice of chains}
He--Jian \cite[Theorems~1.3 and~1.6]{HJ} give oscillation on the dyadic
principal tower of a closed smooth oriented seven-manifold with
Heisenberg fundamental group. For integer \(m\ge2\) their even
and odd normalized degree-two limits are
\((11/15)\log m\) and \((3/5)\log m\), with twice those values
for signed integral and analytic torsion. Their singular multiplier
\((1-x^3z^{-1})(m-t)(1-x)\) has normalized log cokernel torsion
equal to its normalized log singular product minus \((\log n)/n\)
at the dyadic level \(n\). The manifold is nonaspherical.
The thickening in Section~\ref{sec:smooth} uses their general
transfer theorem.

Ganz \cite[Theorem~A and Lemma~12.3]{Ganz} realizes every value
of \([0,L]\) for normalized base-\(p\) log torsion in degree two
on a single closed smooth five-manifold for each prime \(p\) and
\(0<L<\infty\). Completeness in index there specifies index \(p^j\)
at step \(j\). Pro-\(p\) cofinality instead concerns factorization
of every finite \(p\)-group quotient. The normalized rational first Betti limit of two
in those examples excludes \Lsq{}-acyclicity.

Requirebuzz \cite[Theorems~1--2]{Requirebuzz} obtains, for each
integer \(m\ge2\), every nonempty closed subset of \([-2\log m,0]\)
for regular covers of closed hyperbolic three-manifolds and of
\([0,2\log m]\) for
universal covers in dimension five. In dimension three the deck
group is a proper quotient, so the pulled-back chain in the full
fundamental group contains the kernel at every level. In dimension
five the universal cover is noncontractible.
The common cluster sets there consist of diagonal triples for
analytic, topological and integral torsion. In Theorem~2 the
hyperbolic base is fixed while the property-\((T)\) deck quotient
can vary with the desired set. Every normal residual tower for
that cover is cofinal and the possible common cluster sets are
the nonempty closed subsets of the given set. In
Corollary~\ref{cor:man} the full group is fixed and the two
coordinates can be varied independently.

Sihan Chen \cite[Theorems~1.1--1.2]{SiChen} proves positive lower
bounds on first-homology torsion growth in selected profinitely
cofinal characteristic towers of closed hyperbolic three-manifolds.
Ascari--Fruchter \cite{AF} use nonnormal chains. Qilong Guo
\cite[Remark~4.2]{QGuo} uses successive regular double covers of
cusped manifolds and leaves regularity of the composites over the
initial base unasserted. Blanchi \cite{Blanchi} treats \(p\)-adic
approximation in nonnormal towers. In Theorem~\ref{thm:main} both
limits arise from subgroups normal in the full group \(G_1\).

\subsection*{Use of generative AI}
The author used generative AI for mathematical exploration,
proof checking and writing, and takes responsibility for this paper.

\end{document}